\documentclass[12pt,letterpaper]{article}
\usepackage{mathrsfs,amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{enumitem}
\usepackage[backend=biber,style=alphabetic,sorting=nyt,maxnames=99,
  giveninits=true,doi=true,url=false,isbn=false,eprint=true]{biblatex}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{pgfplots,pgfplotstable}
\usepgfplotslibrary{groupplots}
\pgfplotsset{compat=1.18}
\usepackage[affil-it]{authblk}
\usepackage{microtype}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Gluing defects for projected coarse graining in finite spin-foam models},
  pdfauthor={Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[1]
\title{Gluing defects for projected coarse graining\\in finite spin-foam models}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Projecting at an internal boundary removes contributions from states that leave the retained subspace and later return. Let $T$ be a self-adjoint contraction,
$s$ an isometry and $S_j=s^*T^js$. For every composition $n=n_1+\cdots+n_k$
and every Schatten norm on finite matrices,
\[
 \|S_n-S_{n_1}\cdots S_{n_k}\|_p
 \le \biggl(\sum_{i<j}n_in_j\biggr)\|S_2-S_1^2\|_p .
\]
The sharp coefficient counts pairs of steps separated by at least one cut.
For two subdivisions, only pairs separated in exactly one subdivision enter
the comparison bound. We give an exact formula for the difference in terms of first returns
for contractions between possibly different Hilbert spaces.

For a repeated self-adjoint transfer with discarded block of norm at most
$\rho$, a pair at distance $h$ has weight $\rho^{h-1}$. For nested cuts
the sum of these weights is optimal for $0<\rho\le1$, even for positive semidefinite
central Markov convolutions on finite groups with binary partitions.
For these convolutions on a fixed group, averaging over the cells of
any partition into unions of conjugacy classes gives a strictly smaller
coefficient for distinct cut sets when $0<\rho<1$ and $n\ge3$.
The rank of a block matrix of gluing defects counts the additional
states needed for a finite sequence of compressed powers. For every state dimension sufficient to realize $S_0,\ldots,S_{2r-1}$
exactly, the eigenvalues of a Schur complement determine the least
Schatten error at step $2r$.

\end{abstract}

\tableofcontents
\section{Introduction}
\label{sec:introduction}

Gluing two regions in a spin-foam model contracts their amplitudes over a common boundary. Coarse graining often restricts this contraction to a subspace of the boundary states. A discarded state can contribute to the amplitude on the outer boundary if a later transfer brings it back into the retained subspace. We estimate the change in amplitude when the restriction is imposed at different internal boundaries.

Consider a strip of $n$ identical plaquettes with self-adjoint transfer operator $T$ of norm at most one. Let $s\colon V\to\mathcal H$ be the isometric inclusion of the retained states and put $S_n=s^*T^ns$. Gluing two plaquettes before compression gives $S_2$. Compressing each plaquette first gives $S_1^2$. The difference factors as
\begin{equation}
 \Delta=S_2-S_1^2=((I-ss^*)Ts)^*((I-ss^*)Ts).
 \label{eq:intro-diagnostic}
\end{equation}
Once $S_1$ is known, the two-step matrix element on a state $x$ determines $\|(I-ss^*)Tsx\|^2=\langle x,\Delta x\rangle$. If $\Delta=0$, the subspace $sV$ is invariant and any placement of projections gives the same amplitude.

When $\Delta\ne0$, intermediate projections can change the amplitude. In Section~\ref{sec:compression} we show that a cut after step $m$ in a strip of length $m+n$ costs at most $mn\|\Delta\|_p$ in Schatten norm. For several cuts the sharp coefficient counts pairs of steps separated by at least one cut. When two subdivisions are compared directly, only pairs separated in exactly one subdivision enter our estimate. The proof identifies the first return to the retained subspace after an excursion across a cut. It also applies to sequences of different contractions between different boundary spaces. For a single self-adjoint transfer whose discarded block has norm at most $\rho<1$, a pair at distance $h$ contributes at most $\rho^{h-1}\|\Delta\|_p$. Thus the coefficient for a fully subdivided strip grows linearly in its length when $\rho<1$, compared with quadratic growth at $\rho=1$.

These effects occur for elementary gauge kernels. For each $0<a<1/2$ a strictly positive plaquette weight on $\mathbb Z_2\times\mathbb Z_2$ gives transfer eigenvalues $(1,a,-a,0)$. Retaining the vacuum and the normalized sum of the two character modes with eigenvalues $\pm a$ gives
\[
 S_1=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 S_2=\begin{pmatrix}1&0\\0&a^2\end{pmatrix}.
\]
The map $A\mapsto A^2$ fixes $S_1$, yet a two-plaquette measurement detects $a^2$ in the second mode. Positive semidefiniteness of $T$ rules out this particular behavior. Even then, two models can have identical $S_1$ and different $\Delta$. Sections~\ref{sec:category} and~\ref{sec:finite_group} specify the boundary pairings and construct both examples. On this group one can approach the optimal nested-cut bounds by varying the retained mode. A restriction to projections obtained by partitioning the holonomies changes the optimization. For $0<\rho<1$ we prove a strict improvement for distinct cut sets and $n\ge3$ on each fixed finite group, for positive semidefinite Markov transfers given by central convolution. We recover the optimal coefficient with binary partitions on a sequence of finite groups.

For general complexes one must also compare different boundary discretizations. Section~\ref{sec:quantitative_consistency} estimates how errors in individual contractions propagate and how far a family of amplitudes lies from satisfying linear refinement equations. Section~\ref{sec:kan} determines the smallest quotient spaces that preserve prescribed measurements under all subsequent comparisons and gluings. For a strip, the rank of a block matrix of gluing defects gives the number of additional states needed to reproduce $S_0,\ldots,S_{2r+1}$. Among linear realizations of fixed dimension that reproduce the preceding powers, an orthogonal compression attains the least error at step $2r$ simultaneously in all Schatten norms whenever this dimension lies between the two successive Hankel ranks. Section~\ref{sec:implementation} relates the estimates to boundary measurements.

\subsection{Relation to previous work}

Cylindrical consistency requires amplitudes to agree under specified boundary embeddings. This condition and its relation to changes of bulk discretization are central to background-independent renormalization \cite{Dittrich2012CylConsDynamics,Bahr2017BackgroundIndependentRenorm,DittrichSteinhaus2014TimeEvolRefineCoarse,Steinhaus2020ReviewCoarseGraining}. Finite-group models admit both a lattice description and a spin-foam expansion \cite{BahrDittrichRyan2013FiniteGroups}. We use normalized Haar measure and compute the Euler factor relating the resulting partition function to the groupoid normalization of Freed and Quinn \cite{FreedQuinn1993}.

In decorated tensor networks, the choice of retained variables is constrained by the boundary geometry and gauge symmetry \cite{DittrichMizeraSteinhaus2016}. Holonomy formulations and numerical coarse graining track how the effective weights change under contraction \cite{BahrDittrichHellmannKaminski2013HolonomyCoarseGraining,DelcampDittrich2017PhaseDiagramSpinFoams}.
For a fixed transfer and projection, first returns occur in the operator renewal equation of Gr\"unbaum and Vel\'azquez \cite{GrunbaumVelazquez2018}. The discrete Dyson formula in the Mori--Zwanzig formalism gives a related expansion \cite[Appendix~A]{LinLu2021}. For a self-adjoint transfer, the coefficients for excursions of length
$j\ge2$ are $B^*D^{j-2}B$ in the notation of Section~\ref{sec:compression}.

Time-dependent projections occur in the transfer tensors of Pollock
and Modi \cite[Eq.~(19)]{PollockModi2018}. Vanishing of all longer
transfer tensors gives a one-step factorization of the reduced dynamics
\cite[Eqs.~(15)--(16)]{Gherardini2022}. Venturi and Li
\cite{VenturiLi2023} obtain geometric decay of memory terms from a
uniform contraction estimate on projected evolution operators.
We compare two subdivisions by identifying which first returns are
excluded by exactly one set of cuts. The decay estimate requires
a strict contraction only for the motion within the discarded subspace.

In quantum Zeno dynamics, Schmidt compares two uniform subdivisions of a unitary evolution by passing to a common refinement and telescoping twice \cite[Section~2]{Schmidt2003}. For a self-adjoint contraction, the trace estimate of Laptev and Safarov \cite[Theorem~1.2]{LaptevSafarov1996} applied to $x^n$ on $[-1,1]$ gives
\[
 |\operatorname{tr}(S_n-S_1^n)|\le \binom n2\operatorname{tr}(S_2-S_1^2)
 \qquad(n\ge2).
\]
Here $\sup_{|x|\le1}|(x^n)''|=n(n-1)$. Theorem~\ref{thm:compression_schedules} controls the trace norm of the difference, as well as the other Schatten norms, for arbitrary block lengths.

Lu studies coarse graining, merging and contraction as classes of morphisms closed under composition in the causal-net category \cite{Lu2022CausalNetCategory}. Rodriguez Zarate formulates Hamiltonian renormalization in terms of resolution spaces, embeddings and projections \cite{RodriguezZarate2025}. For a given map of configuration spaces, the reference measures determine the adjoint of pullback and the norm used to compare boundary kernels.

Bruno, Colafranceschi, Mele and Rovelli obtain a topological quantum field theory under their hypotheses on boundary embeddings, gluing and norm convergence \cite[Theorem~5.1 of the preprint]{BrunoColafranceschiMeleRovelli2026ContinuumLimit}. Our estimates concern finite products. Extending them to a family of refinements requires control of the constants as the boundary spaces grow. For example, a compatible functional on a directed union of Hilbert spaces with isometric embeddings extends continuously to the completion precisely when its restrictions are uniformly bounded. Restricting an extension gives necessity. Conversely, a common bound on the restrictions bounds the functional on the dense union.

\subsection{Conventions}

All vector spaces are complex. We put $1/\infty=0$ for norm exponents. Inner products are conjugate-linear in the first argument. Finite configuration spaces carry strictly positive reference probabilities. Interaction weights may be complex. Amplitudes are linear functionals, and gluing uses a bilinear pairing. We compare maps with the same domain, codomain and normalization. In the normalized finite-group examples the vacuum is the constant function $\mathbf1$. It has unit norm and is fixed by the transfer.
\section{Compression of transfer operators}\label{sec:compression}

\subsection{The two-step defect}
\label{subsec:compression_estimates}
Let $T$ act on a finite-dimensional Hilbert space $\mathcal H$, and let $s\colon V\to\mathcal H$ be an isometry. Write
\[
 P=ss^*,\qquad Q=I-P,\qquad S_n=s^*T^ns\quad(n\geq 0).
\]
In particular, $S_0=I_V$. A composition $\pi=(n_1,\ldots,n_k)$ of $n$ is an ordered list of positive integers with sum $n$. The corresponding product is
\[
 S_\pi=S_{n_1}\cdots S_{n_k}
      =s^*T^{n_1}(PT^{n_2})\cdots(PT^{n_k})s
 \qquad(k\geq 2),
\]
with $S_{(n)}=S_n$. Thus each cut between consecutive blocks inserts one projection. We call $S_n-S_\pi$ the gluing defect for $\pi$ and write $R_{m,n}=S_{m+n}-S_mS_n$ for two blocks.

For a map $X$ between finite-dimensional Hilbert spaces, set $|X|=(X^*X)^{1/2}$. We use the Schatten norms $\|X\|_p=(\operatorname{tr}|X|^p)^{1/p}$ for $1\leq p<\infty$ and the operator norm $\|X\|_\infty=\|X\|_{\mathrm{op}}$. The case $p=2$ gives the Hilbert--Schmidt norm. We use the ideal property $\|UXV\|_p\leq\|U\|_{\mathrm{op}}\|X\|_p\|V\|_{\mathrm{op}}$ and the Schatten H\"older inequality \cite[Chap.~2]{Simon2005}.
\begin{theorem}[Gluing defects for compressed powers]
\label{thm:compression_schedules}
Suppose that $T=T^*$ and $\|T\|_{\mathrm{op}}\leq1$. For $1\leq p\leq\infty$, set
\[
 B=QTs,\qquad \Delta=S_2-S_1^2,
 \qquad \delta_p=\|\Delta\|_p.
\]
We also write $\delta_{\mathrm{op}}=\delta=\delta_\infty$ and
$\delta_{\mathrm{HS}}=\delta_2$.
Then, for every $m,n\geq1$,
\begin{align}
 \Delta&=B^*B,\qquad
 \delta_p=\|B\|_{2p}^2,
 \label{eq:two_step_leakage}\\
 S_{m+n}-S_mS_n
   &=(QT^ms)^*(QT^ns),
 \label{eq:compression_return_identity}\\
 \|S_{m+n}-S_mS_n\|_p
   &\leq mn\,\delta_p.
 \label{eq:compression_pair_bound}
\end{align}
Here $2p=\infty$ when $p=\infty$. For every composition
$\pi=(n_1,\ldots,n_k)$ of $n$,
\begin{equation}
 \|S_n-S_\pi\|_p
 \leq C(\pi)\delta_p,
 \qquad
 C(\pi)=\sum_{i<j}n_in_j
       =\frac{n^2-\sum_i n_i^2}{2}.
 \label{eq:compression_schedule_bound}
\end{equation}
In particular,
\begin{equation}
 \|S_n-S_1^n\|_p\leq\binom n2\delta_p.
 \label{eq:compression_schedule_comparison}
\end{equation}
The following five conditions are equivalent.
\begin{enumerate}[label=(\roman*),leftmargin=2.4em]
 \item $\Delta=0$.
 \item $QTs=0$.
 \item $T(sV)\subseteq sV$.
 \item $S_n=S_1^n$ for every $n\geq0$.
 \item $S_{m+n}=S_mS_n$ for every $m,n\geq0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Insert $I=P+Q$ between $T^m$ and $T^n$. Since $P=ss^*$,
\[
 s^*T^{m+n}s-s^*T^ms\,s^*T^ns
   =s^*T^mQT^ns.
\]
Self-adjointness gives~\eqref{eq:compression_return_identity}, and $m=n=1$
gives $\Delta=B^*B$. The singular values of $B^*B$ are the squares of the
singular values of $B$, proving~\eqref{eq:two_step_leakage}.

Let $b_j=QT^js\colon V\to Q\mathcal H$ and
$D=QTQ|_{Q\mathcal H}$. Both $D$ and the operators $S_j$ are contractions. Decomposing $T^js=sS_j+b_j$ gives
\[
 b_0=0,\qquad b_{j+1}=BS_j+Db_j,
 \qquad
 b_j=\sum_{\ell=0}^{j-1}D^{j-1-\ell}BS_\ell.
\]
The ideal property and triangle inequality for Schatten norms imply
\[
 \|b_j\|_{2p}\leq j\|B\|_{2p}.
\]
The Schatten H\"older inequality gives
\[
 \|b_m^*b_n\|_p\leq\|b_m\|_{2p}\|b_n\|_{2p}
 \leq mn\|B\|_{2p}^2=mn\delta_p.
\]
Together with~\eqref{eq:compression_return_identity}, this proves~\eqref{eq:compression_pair_bound}. At $p=\infty$ the first inequality is submultiplicativity of the operator norm.

The bound~\eqref{eq:compression_schedule_bound} is an equality for $k=1$. For $k\geq2$, put $r=n_2+\cdots+n_k$ and
write
\[
 S_n-S_{n_1}\cdots S_{n_k}
  =(S_n-S_{n_1}S_r)
   +S_{n_1}(S_r-S_{n_2}\cdots S_{n_k}).
\]
The first term has norm at most $n_1r\delta_p$. Multiplication by
$S_{n_1}$ does not increase a Schatten norm. Induction on $k$ yields
$\sum_{i<j}n_in_j\delta_p$. Taking all block lengths equal to one gives~\eqref{eq:compression_schedule_comparison}.

Finally, $\Delta=0$ is equivalent to $B=0$, hence to invariance of $sV$.
In that case $Ts=sS_1$ and induction gives $T^ns=sS_1^n$, hence $S_{m+n}=S_1^{m+n}=S_mS_n$. Conversely,
$S_2=S_1^2$ follows from either (iv) or (v), completing the equivalence.
\end{proof}

The inequality $\Delta\geq0$ is the Schwarz inequality for the unital completely positive compression map $X\mapsto s^*Xs$ \cite[Corollary~2.8]{Choi1974Schwarz}. The multiplicative-domain theorem \cite[Theorem~3.1]{Choi1974Schwarz} also explains why equality for a self-adjoint $T$ implies exact composition of its powers. The factor $C(\pi)$ counts pairs of elementary steps in distinct blocks. It depends only on the block lengths. The norm of $\Delta$ can depend strongly on dimension, as Proposition~\ref{prop:finite_group_parallel_channels} illustrates.

\begin{corollary}[Optimality for each composition]
\label{cor:sharp_schedule_bound}
For each fixed composition $\pi$, the constant $C(\pi)$ in
\eqref{eq:compression_schedule_bound} is optimal over the self-adjoint
contractions and isometric inclusions in Theorem~\ref{thm:compression_schedules}.
It remains optimal when $0\leq T\leq I$ is required.
\end{corollary}

\begin{proof}
For $0<\varepsilon<1/2$, take
\[
 T_\varepsilon=
 \begin{pmatrix}1-\varepsilon&\varepsilon\\
                 \varepsilon&1-\varepsilon\end{pmatrix},
 \qquad s:\mathbb C\to\mathbb C^2,\quad sz=(z,0).
\]
The eigenvalues of $T_\varepsilon$ are $1$ and $1-2\varepsilon$, and
\[
 S_j=\frac{1+(1-2\varepsilon)^j}{2},
 \qquad \Delta=\varepsilon^2.
\]
For a fixed positive integer $j$,
$S_j=1-j\varepsilon+j(j-1)\varepsilon^2+O(\varepsilon^3)$.
Since $n=\sum_i n_i$, multiplying the expansions gives
\begin{align*}
 S_n-\prod_iS_{n_i}
 &=\left(n(n-1)-\sum_i n_i(n_i-1)-\sum_{i<j}n_in_j\right)
       \varepsilon^2+O(\varepsilon^3)\\
 &=C(\pi)\varepsilon^2+O(\varepsilon^3).
\end{align*}
The remainder constant may depend on the fixed composition. All Schatten
norms of a scalar equal its absolute value. Dividing by $\delta_p=
\varepsilon^2$ and letting $\varepsilon\downarrow0$ proves optimality.
\end{proof}

Self-adjointness gives $\Delta=B^*B$ and the adjoint factorization in~\eqref{eq:compression_return_identity}. For an
arbitrary $T$, the algebraic identity
\begin{equation}
 S_{m+n}-S_mS_n=s^*T^mQT^ns
 \label{eq:general_compression_identity}
\end{equation}
still holds, and
\begin{equation*}
 \|S_{m+n}-S_mS_n\|_{\mathrm{op}}
 \leq \|s^*T^mQ\|_{\mathrm{op}}\,\|QT^ns\|_{\mathrm{op}}.
\end{equation*}
For example, if $T=\left(\begin{smallmatrix}0&0\\1&0\end{smallmatrix}\right)$ and $sz=(z,0)$, then $S_j=0$ for every $j\geq1$, although $Ts\ne0$ and $\operatorname{im}(Ts)\subseteq Q\mathcal H$. Thus the equivalence between zero residual and invariance uses self-adjointness.

\subsection{Changing boundary spaces and two sets of cuts}
\label{subsec:returns}

Let $T_i\colon\mathcal H_{i-1}\to\mathcal H_i$ be contractions between finite-dimensional Hilbert spaces for $1\le i\le n$. For each $0\le i\le n$ fix an isometry $s_i\colon V_i\to\mathcal H_i$, and set
$P_i=s_is_i^*$, $Q_i=I-P_i$ and $W_i=Q_i\mathcal H_i$. In the decompositions
$\mathcal H_i\simeq V_i\oplus W_i$ write $A_i=s_i^*T_is_{i-1}$ and
\[
 T_i=\begin{pmatrix}A_i&C_i\\ B_i&D_i\end{pmatrix},
 \qquad
 B_i=Q_iT_i s_{i-1},\quad C_i=s_i^*T_i|_{W_{i-1}},\quad
 D_i=Q_iT_i|_{W_{i-1}}.
\]
For $0\le a\le b\le n$ put $U_{b:a}=s_b^*T_b\cdots T_{a+1}s_a$,
with $U_{a:a}=I_{V_a}$. A set of cuts $K\subseteq\{1,\ldots,n-1\}$
inserts $P_c$ after $T_c$ for each $c\in K$. Thus for
$0=c_0<c_1<\dots<c_k=n$ with interior points $K$ the resulting operator is
\[
 F_K=U_{c_k:c_{k-1}}\cdots U_{c_1:c_0}.
\]
For a single repeated transfer and a fixed inclusion, the block lengths in product order give
\[
 F_K=S_\pi,\qquad \pi=(c_k-c_{k-1},\ldots,c_1-c_0).
\]
The set of pairs separated by $K$ is
\[
 \mathcal P(K)=\{(i,j):1\le i<j\le n,\ K\cap\{i,\ldots,j-1\}\ne\varnothing\}.
\]
In particular $|\mathcal P(K)|=C(\pi)$. A state can leave the retained space
at step $i$ and first return at step $j$ through the operator
\begin{equation}
 E_{j,i}=C_jD_{j-1}\cdots D_{i+1}B_i\colon V_{i-1}\longrightarrow V_j,
 \qquad E_{i+1,i}=C_{i+1}B_i.
 \label{eq:first-return}
\end{equation}

\begin{theorem}[Comparison of two subdivisions]\label{thm:two-cuts}
For cut sets $K,L$ and $1\le p\le\infty$, put
$\mathcal A=\mathcal P(K)\mathbin{\triangle}\mathcal P(L)$, where
$\triangle$ denotes symmetric difference. Let $F^K_{b:a}$ denote the
product on the subinterval $[a,b]$ with cuts in $K\cap(a,b)$ and
$F^K_{a:a}=I_{V_a}$. With
$\sigma_{ij}=\mathbf1_{\mathcal P(L)}(i,j)-\mathbf1_{\mathcal P(K)}(i,j)$,
\[
 F_K-F_L=\sum_{(i,j)\in\mathcal A}\sigma_{ij}\,F^K_{n:j}E_{j,i}F^L_{i-1:0}.
\]
Consequently
\begin{align}
 \|F_K-F_L\|_p
 &\le\sum_{(i,j)\in\mathcal A}\|E_{j,i}\|_p \label{eq:cross-pairs}\\
 &\le\sum_{(i,j)\in\mathcal A}
       \|C_j\|_{2p}\|B_i\|_{2p}
       \prod_{\ell=i+1}^{j-1}\|D_\ell\|_{\mathrm{op}}. \label{eq:cross-weights}
\end{align}
\par
\noindent Exact agreement on all subintervals is equivalent to $E_{j,i}=0$ for all $i<j$.
\end{theorem}

\begin{proof}
On $\bigoplus_{a=0}^n V_a$ define the strictly lower triangular block
matrix $R_K$ by
\[
 (R_K)_{b,a}=
 \begin{cases}
 A_b,&b=a+1,\\
 E_{b,a+1},&b\ge a+2,\ (a+1,b)\notin\mathcal P(K),\\
 0,&\text{otherwise}.
 \end{cases}
\]
A transition from $a$ to $b$ in this matrix starts and ends in the retained
spaces and visits only discarded spaces at strictly intermediate
positions. Such a transition is allowed exactly when it crosses no cut.
Expand $I=P_\ell+Q_\ell$ at every uncut interior position in $F^K_{b:a}$.
For each term, the consecutive visits to retained spaces, including both endpoints,
give a unique subdivision into these transitions. Conversely, every increasing
sequence of visits containing all prescribed cuts contributes the
corresponding product of blocks. Thus, for $b\ge a$,
\[
 F^K_{b:a}=\bigl(I+R_K+\cdots+R_K^n\bigr)_{b,a}
          =\bigl((I-R_K)^{-1}\bigr)_{b,a}.
\]
The one-step blocks cancel in $R_K-R_L$. The $(n,0)$ block of
\[
 (I-R_K)^{-1}-(I-R_L)^{-1}
 =(I-R_K)^{-1}(R_K-R_L)(I-R_L)^{-1}
\]
gives the stated formula with the indicated signs. Every exterior
factor is a contraction, so the ideal property gives~\eqref{eq:cross-pairs}.
H\"older's inequality gives~\eqref{eq:cross-weights}.

For a single insertion on $[a,b]$, take $K=\varnothing$ and $L=\{c\}$ with $a<c<b$. Since $i\le c<j$, both exterior intervals are uncut. Thus
\begin{equation}
 U_{b:a}-U_{b:c}U_{c:a}
   =\sum_{a<i\le c<j\le b} U_{b:j}E_{j,i}U_{i-1:a}.
 \label{eq:insertion}
\end{equation}

If all first returns vanish, the signed sum gives $F^K_{b:a}=U_{b:a}$ for every $[a,b]$ and every $K$.
Conversely, in the interval from $i-1$ to $j$ insert just the cut $i$.
The difference is $\sum_{t=i+1}^j U_{j:t}E_{t,i}$. Its vanishing first gives
$E_{i+1,i}=0$ and then $E_{j,i}=0$ by induction on $j-i$.
\end{proof}

Testing all subintervals is essential. For $n=3$, take every $\mathcal H_i$
equal to $\mathbb C^2$ and retain the first coordinate. Let $T_1,T_2$
interchange the coordinates and $T_3=0$. Every product on $[0,3]$
vanishes, whereas $E_{2,1}=1$ on $[0,2]$.

\begin{corollary}[Decay in the discarded subspace]\label{cor:geometric}
Under the hypotheses of Theorem~\ref{thm:compression_schedules}, suppose
$\|D\|_{\mathrm{op}}\le\rho\le1$, where $D=QT|_{Q\mathcal H}$. Then
\begin{equation}
 \|F_K-F_L\|_p\le \delta_p\,d_\rho(K,L),\qquad
 d_\rho(K,L)=\sum_{(i,j)\in\mathcal A}\rho^{j-i-1}.
 \label{eq:weighted-distance}
\end{equation}
Here $\rho^0=1$ also at $\rho=0$. For $\rho<1$,
\begin{equation}
 d_\rho(K,L)\le
 \min\left\{\frac{|K\mathbin{\triangle}L|}{(1-\rho)^2},
       \frac{n-1-n\rho+\rho^n}{(1-\rho)^2}\right\}.
 \label{eq:geometric-scale}
\end{equation}
For fixed nested cut sets the coefficient in~\eqref{eq:weighted-distance}
is optimal for each $0<\rho\le1$, even among positive contractions.
\end{corollary}

\begin{proof}
Here $E_{j,i}=B^*D^{j-i-1}B$ and $\|B\|_{2p}^2=\delta_p$.
Each pair in $\mathcal A$ straddles a cut in $K\mathbin{\triangle}L$. For $\rho<1$ and a given cut $c$ the sum over $i\le c<j$ is bounded by
$\sum_{u,v\ge0}\rho^{u+v}=(1-\rho)^{-2}$. Summing instead over all pairs
gives $\sum_{h=1}^{n-1}(n-h)\rho^{h-1}$, the second expression
in~\eqref{eq:geometric-scale}.

Let $K\subseteq L$ and retain the first coordinate in $\mathbb C^2$.
For $0<\rho<1$ take
\[
 T_\varepsilon=
 \begin{pmatrix}
 1-\varepsilon^2/(1-\rho)&\varepsilon\\
 \varepsilon&\rho
 \end{pmatrix},
 \qquad 0<\varepsilon^2<\rho(1-\rho).
\]
The eigenvalues are $1$ and $\rho-\varepsilon^2/(1-\rho)$. In this example
$\Delta=\varepsilon^2$ and $E_{j,i}=\varepsilon^2\rho^{j-i-1}$.
As $\varepsilon\downarrow0$, every compressed block of fixed length tends
to the scalar $1$. Divide the signed sum in Theorem~\ref{thm:two-cuts}
by $\varepsilon^2$ and pass to the limit. Each newly separated pair
contributes $\rho^{j-i-1}$ with the same sign. For $\rho=1$ the example
in Corollary~\ref{cor:sharp_schedule_bound} gives the same limit with
$D=1-\varepsilon$. The scalar limits hold in every Schatten norm.
\end{proof}

The dependence on length governs the error when the two-step defect tends to zero. For the
two-dimensional example with fixed $0<\rho<1$, take $n=\lfloor t/\varepsilon^2\rfloor$,
$t>0$. The unit eigenvector for eigenvalue $1$ is proportional to
$(1,\varepsilon/(1-\rho))$, so $S_n\to1$ uniformly in $n\ge0$ as
$\varepsilon\downarrow0$. Meanwhile $S_1^n\to\exp(-t/(1-\rho))$. Thus
for a family with $\rho$ bounded away from one, $n\delta_p\to0$ implies
$\sup_K\|S_n-F_K\|_p\to0$ by~\eqref{eq:geometric-scale}. Boundedness of
$n\delta_p$ alone permits a nonzero limiting error.

Without a common upper bound strictly below one for $\|D\|_{\mathrm{op}}$, the quadratic
scale in~\eqref{eq:compression_schedule_comparison} is also necessary in
general. In Corollary~\ref{cor:sharp_schedule_bound} take
$n=\lfloor t/\varepsilon\rfloor$ with $t>0$. Then $n^2\delta_p\to t^2$ and
\[
 S_n-S_1^n=\frac{1+(1-2\varepsilon)^n}{2}-(1-\varepsilon)^n
 \longrightarrow \tfrac12(1-e^{-t})^2 .
\]

When $\rho=1$, $d_1(K,L)=2|\mathcal P(K\cup L)|-|\mathcal P(K)|-|\mathcal P(L)|$.
The first incomparable cut sets are $K=\{1\}$ and $L=\{2\}$ for $n=3$. Then
$F_L-F_K=S_1S_2-S_2S_1$ and $d_\rho(K,L)=2$ for every $\rho$. An upper bound in terms of the spectral
diameter follows from Kittaneh's commutator inequality \cite{Kittaneh2007}
and the pinching argument of Bhatia and Kittaneh \cite[Eqs.~(3) and~(24)]{BhatiaKittaneh2008}.
The issue for compressed transfers is whether the optimal constants persist
when $S_1$ and $\Delta$ must come from the same $T$ and $s$.

\begin{proposition}[Two cuts on a three-step strip]\label{prop:commutator}
Under the hypotheses of Theorem~\ref{thm:compression_schedules}, let $V\ne0$
and put $d_A=\lambda_{\max}(S_1)-\lambda_{\min}(S_1)$. Then
\[
 \|S_1S_2-S_2S_1\|_p
 \le 2^{1/p-1}d_A\delta_p
 \le 2^{1/p}\delta_p ,
\]
where $2^{1/\infty}=1$. The optimal uniform coefficient of $\delta_p$ is
$2^{1/p}$ for self-adjoint contractions and $2^{1/p-1}$ for positive contractions.
\end{proposition}
\begin{proof}
Write $A=S_1$. Since $S_2=A^2+\Delta$, the difference is $[A,\Delta]$.
For $d_A=0$ it vanishes. Otherwise subtract the midpoint of the spectral
interval from $A$ and divide by $d_A/2$ to obtain a self-adjoint contraction
$R$. For completeness we give the pinching argument in Schatten norms.
In an eigenbasis, $R$ is a convex combination of diagonal sign matrices.
It suffices by convexity to bound $\|[U,\Delta]\|_p$ for such a sign matrix $U$.
Using its two eigenspaces, write
\[
 \Delta=\begin{pmatrix}X&Z\\Z^*&Y\end{pmatrix},\qquad
 \frac{\Delta-U\Delta U}{2}=\begin{pmatrix}0&Z\\Z^*&0\end{pmatrix}\le\frac{\Delta}{2}.
\]
The positive eigenvalues of the off-diagonal block matrix are the nonzero singular
values of $Z$. The min--max principle yields $2s_j(Z)\le\lambda_j(\Delta)$
in decreasing order. Hence
$\|[U,\Delta]\|_p=2\,2^{1/p}\|Z\|_p\le 2^{1/p}\delta_p$.
Rescaling gives the first inequality. The spectral diameter is at most
two in general and at most one if $0\le T\le I$.

For $0<\varepsilon<1$ put $a=\sqrt{1-\varepsilon^2}$ and retain the first
two coordinates of
\[
 T=\begin{pmatrix}
 a&0&\varepsilon/\sqrt2\\
 0&-a&\varepsilon/\sqrt2\\
 \varepsilon/\sqrt2&\varepsilon/\sqrt2&0
 \end{pmatrix}.
\]
Its characteristic polynomial is $t(t^2-1)$. The defect $\Delta$ has all four
entries equal to $\varepsilon^2/2$ and rank one. Both singular values of
$[A,\Delta]$ equal $a\varepsilon^2$, giving the ratio $2^{1/p}a$ as claimed
in the limit $\varepsilon\downarrow0$.

The affine bijection $T\mapsto (I+T)/2$ from self-adjoint contractions
to positive contractions sends $A$ to $(I+A)/2$ and $\Delta$ to $\Delta/4$.
It therefore halves the ratio $\|[A,\Delta]\|_p/\|\Delta\|_p$ whenever
$\Delta\ne0$, which proves optimality in the positive semidefinite class. In the self-adjoint class the coefficient improves on $d_1(K,L)=2$ precisely when $p>1$.
\end{proof}

\begin{remark}[Hilbert spaces of arbitrary dimension]
Theorem~\ref{thm:two-cuts} also holds on Hilbert spaces of arbitrary dimension.
For $p<\infty$ assume that each $E_{j,i}$ in the sum belongs to the Schatten
class $\mathcal S_p$ for~\eqref{eq:cross-pairs}, or that the corresponding
$B_i$ and $C_j$ belong to $\mathcal S_{2p}$ for~\eqref{eq:cross-weights}.
The expansion is finite, and the Schatten inequalities hold on Hilbert spaces
\cite{Simon2005}. In the self-adjoint case $\Delta\in\mathcal S_p$ is equivalent
to $B\in\mathcal S_{2p}$ by polar decomposition. The operator norm estimates
hold for bounded contractions without compactness assumptions.
\end{remark}

\section{Finite boundary comparisons and tensor gluing}
\label{sec:category}

A refinement changes the variables used to describe a region. Gluing joins regions along an interface. For a finite state sum the first operation averages a density over the forgotten variables, and the second contracts two kernels. We specify when these sums agree.

\subsection{Configuration presentations and boundary maps}
\label{subsec:finite-presentations}

A finite probability space is a nonempty finite set $S$ with strictly positive weights $\nu_S(s)$ satisfying $\sum_s\nu_S(s)=1$. A map $q:S'\to S$ is measure preserving if $q_*\nu_{S'}=\nu_S$. Such a map is surjective. Write $\mathsf{FP}$ for the category of finite probability spaces and measure-preserving maps, using finite subsets of a fixed universe so that the category is small.

\begin{definition}[Finite configuration presentation]
\label{def:configuration-presentation}
A configuration presentation is a tuple
\[
 D=(\Omega_D,B_D,p_D,\lambda_D,\nu_D),
 \qquad (p_D)_*\lambda_D=\nu_D,
\]
where $(\Omega_D,\lambda_D)$ and $(B_D,\nu_D)$ are finite probability spaces and $p_D:\Omega_D\to B_D$ records the boundary configuration. A comparison arrow $r:D\to D'$ is a pair of measure-preserving maps
\[
 q_r:\Omega_{D'}\longrightarrow\Omega_D,
 \qquad q_r^{\partial}:B_{D'}\longrightarrow B_D
\]
such that
\begin{equation}
 p_Dq_r=q_r^{\partial}p_{D'}.
 \label{eq:presentation-square}
\end{equation}
The category of these presentations is denoted by $\mathcal D$. Each model selects a subcategory of admissible comparisons.
\end{definition}

Thus the arrow $D\to D'$ points from coarse variables to fine variables, while $q_r$ forgets fine information. If $s:D'\to D''$, then
\[
 q_{sr}=q_rq_s,
 \qquad q_{sr}^{\partial}=q_r^{\partial}q_s^{\partial}.
\]
The identity consists of the two identity maps. Equation~\eqref{eq:presentation-square} is preserved by composition, so these rules define a category. Presentations may carry a region label, with comparisons restricted to a fixed label.

The boundary assignment is the functor
\begin{equation}
 \partial:\mathcal D\longrightarrow\mathsf{FP}^{\mathrm{op}},
 \qquad \partial D=(B_D,\nu_D),
 \qquad \partial r=(q_r^{\partial})^{\mathrm{op}}.
 \label{eq:boundary-functor-finite}
\end{equation}
An interface is a boundary object of $\mathsf{FP}$, together with the channel identifications required for a specified gluing. Its role in composition will be defined in Section~\ref{subsec:tensor-gluing-finite}.

For a finite probability space $B$, put
\[
 H(B)=\{\psi:B\to\mathbb C\},
 \qquad
 \langle\psi,\phi\rangle_B
   =\sum_{b\in B}\nu_B(b)\overline{\psi(b)}\phi(b).
\]
Pullback along a measure-preserving map gives an isometric embedding. Consequently
\begin{equation}
 H:\mathcal D\longrightarrow\mathbf{FinHilb},
 \qquad H(D)=H(B_D),\qquad
 H(r)\psi=\psi\circ q_r^{\partial},
 \label{eq:finite-boundary-functor}
\end{equation}
is a covariant functor. The morphisms in $\mathbf{FinHilb}$ are all linear maps. Each $H(r)$ is isometric since $(q_r^\partial)_*\nu_{D'}=\nu_D$.

\subsection{Amplitudes and exact integration}
\label{subsec:finite-amplitudes}

A complex weight $w_D:\Omega_D\to\mathbb C$ determines the linear amplitude
\begin{equation}
 A_D(\psi)
   =\sum_{\omega\in\Omega_D}
      \lambda_D(\omega)w_D(\omega)\psi(p_D\omega).
 \label{eq:finite-state-amplitude}
\end{equation}
The weight may include local interaction factors, gauge fixing, and normalization factors. Its boundary density is
\begin{equation}
 K_D(b)=\frac{1}{\nu_D(b)}
       \sum_{p_D\omega=b}\lambda_D(\omega)w_D(\omega),
 \qquad
 A_D(\psi)=\sum_b\nu_D(b)K_D(b)\psi(b).
 \label{eq:boundary-density}
\end{equation}
The last expression uses a complex-bilinear pairing. The Hilbert norm above supplies the associated norm on linear functionals.

\begin{definition}[Refinement compatibility]
\label{def:refinement-compatibility}
A family $A=(A_D)$ is compatible with a comparison arrow $r:D\to D'$ if
\begin{equation}
 A_{D'}H(r)=A_D.
 \label{eq:refinement-compatibility-finite}
\end{equation}
Its unnormalized refinement residual is the functional
\[
 R_r(A)=A_{D'}H(r)-A_D\in H(D)^*.
\]
Compatibility on a comparison subcategory means that $A$ is a cocone from $H$ to the constant functor with value $\mathbb C$.
\end{definition}

For a measure-preserving map $q:S'\to S$, define weighted pushforward of densities by
\begin{equation}
 (q_! f)(s)
   =\frac{1}{\nu_S(s)}
      \sum_{q(s')=s}\nu_{S'}(s')f(s').
 \label{eq:weighted-density-pushforward}
\end{equation}
This is conditional expectation onto the coarse variables. It satisfies $(qq')_!=q_!q'_!$.

\begin{proposition}
\label{prop:exact-finite-integration}
For a comparison arrow $r:D\to D'$ one has
\[
 A_{D'}H(r)=A_D
 \quad\Longleftrightarrow\quad
 (q_r^{\partial})_!K_{D'}=K_D.
\]
In particular, choosing $w_D=(q_r)_!w_{D'}$ gives refinement compatibility. Exact integration along a composite comparison agrees with successive integration along its factors.
\end{proposition}

\begin{proof}
For every $\psi\in H(B_D)$,
\[
 A_{D'}H(r)(\psi)
   =\sum_{b\in B_D}\nu_D(b)
       \bigl((q_r^{\partial})_!K_{D'}\bigr)(b)\psi(b).
\]
Testing the coordinate functions proves the equivalence. If $w_D=(q_r)_!w_{D'}$, then~\eqref{eq:presentation-square} gives
\[
 \sum_{\omega'}\lambda_{D'}(\omega')w_{D'}(\omega')
          \psi(p_Dq_r\omega')
   =\sum_{\omega}\lambda_D(\omega)
          ((q_r)_!w_{D'})(\omega)\psi(p_D\omega).
\]
This is~\eqref{eq:refinement-compatibility-finite}. The composite statement follows by regrouping the finite sums in~\eqref{eq:weighted-density-pushforward}.
\end{proof}

For a fixed $A_D$, this single comparison prescribes $A_{D'}$ on $\operatorname{im}H(r)$. If the embedding is proper, other comparisons may constrain the values on a complement.

\subsection{Tensor diagrams and boundary gluing}
\label{subsec:tensor-gluing-finite}

Fix a collection of channel types, each specified by a finite probability space. An object is a finite ordered list of channel types, with concatenation as tensor product and the empty list as tensor unit. A generating vertex has an ordered input list, an ordered output list, and a linear map between the corresponding tensor products of state spaces. Morphisms are finite directed acyclic string diagrams of these vertices, modulo graph isomorphisms preserving types, vertex labels, port orders, and external boundary orders. Identity wires and wire permutations are included. Composition joins matching outputs to inputs, and tensor product is ordered disjoint union. These operations define the free symmetric monoidal category on the chosen typed vertices.

Evaluation sends a channel $X$ to $H(X)$, a vertex to its assigned linear map, and wire permutations to the corresponding permutations of tensor factors. A linear extension of the vertex order gives a composite linear map. Interchanging two independent vertices leaves this map unchanged by the interchange law. Thus evaluation is well defined and is a symmetric monoidal functor to $\mathbf{FinVect}_{\mathbb C}$. This is the usual string-diagram construction \cite{Selinger2011GraphicalLanguages}.

A kernel $K:Y\times X\to\mathbb C$ represents the map
\begin{equation}
 (T_K\psi)(y)=\sum_{x\in X}\nu_X(x)K(y,x)\psi(x).
 \label{eq:weighted-kernel-map}
\end{equation}
The identification $H(Y\times X)\cong H(Y)\otimes H(X)^*$ uses the bilinear pairing $\sum_x\nu_X(x)f(x)g(x)$. In these coordinates the identity kernel is
\begin{equation}
 K_{\mathrm{id},X}(x',x)
       =\frac{\mathbf 1_{\{x'=x\}}}{\nu_X(x)}.
 \label{eq:weighted-identity-kernel}
\end{equation}

\begin{definition}[Interface contraction]
\label{def:interface-contraction}
Let $K_1:U\times X\to\mathbb C$ and $K_2:Y\times U\to\mathbb C$. Their gluing along the boundary channel $U$ is
\begin{equation}
 \mathcal C_U(K_2,K_1)(y,x)
   =\sum_{u\in U}\nu_U(u)K_2(y,u)K_1(u,x).
 \label{eq:physical-kernel-contraction}
\end{equation}
For a prescribed kernel $K_D$ of the assembled region, the gluing residual is
\begin{equation}
 G_{D;2,1}=K_D-\mathcal C_U(K_2,K_1).
 \label{eq:physical-gluing-residual}
\end{equation}
The kernel coordinates already identify the incoming channel with the dual of the outgoing one. For group holonomies this identification inverts the incoming variable. Section~\ref{subsec:finite_group_annular_kernels} gives the change of variables explicitly.
\end{definition}

\begin{proposition}
\label{prop:finite-tensor-composition}
Interface contraction satisfies
\[
 T_{\mathcal C_U(K_2,K_1)}=T_{K_2}T_{K_1}.
\]
It is associative, has the kernels~\eqref{eq:weighted-identity-kernel} as units, and is compatible with parallel tensor product. Let $\widetilde K$ be the kernel of a linear map
\[
 \widetilde T:H(X)\otimes H(U)
       \longrightarrow H(Y)\otimes H(U).
\]
Closing its two $U$ ports gives the partial trace, with kernel
\begin{equation}
 (\operatorname{Tr}^{U}\widetilde K)(y,x)
       =\sum_{u\in U}\nu_U(u)\widetilde K(y,u;x,u).
 \label{eq:typed-weighted-trace}
\end{equation}
\end{proposition}

\begin{proof}
The composition identity follows by substituting~\eqref{eq:weighted-kernel-map} twice. Associativity and compatibility with parallel composition follow from interchange of finite sums. Formula~\eqref{eq:weighted-identity-kernel} gives the unit identities directly. The vectors $\mathbf 1_{\{u\}}/\sqrt{\nu_U(u)}$ form an orthonormal basis. Evaluating the ordinary finite-dimensional partial trace in this basis gives~\eqref{eq:typed-weighted-trace}.
\end{proof}

The trace in Proposition~\ref{prop:finite-tensor-composition} has both an input and an output $U$ factor. Its coherence properties are the standard traced-monoidal identities \cite{JoyalStreetVerity1996TracedMonoidal}. The partial trace is taken in the target category of vector spaces. Closing a wire can create a cycle, so the resulting network need not belong to the acyclic source category.

Two factorizations with a common domain and codomain can be compared after closing a shared channel. Consider
\[
\begin{aligned}
 a&:H(X)\otimes H(U)\longrightarrow H(A)\otimes H(U),&
 b&:H(A)\otimes H(U)\longrightarrow H(Y)\otimes H(U),\\
 c&:H(X)\otimes H(U)\longrightarrow H(B)\otimes H(U),&
 d&:H(B)\otimes H(U)\longrightarrow H(Y)\otimes H(U).
\end{aligned}
\]
Their difference after partial trace is
\begin{equation}
 R_{\diamond}=\operatorname{Tr}^{U}(ba)-\operatorname{Tr}^{U}(dc)
       :H(X)\longrightarrow H(Y).
 \label{eq:typed-diamond-residual}
\end{equation}

\begin{proposition}[A refinement--gluing square]
\label{prop:refinement-gluing-square}
Let $q_X:X'\to X$, $q_U:U'\to U$, and $q_Y:Y'\to Y$ be measure-preserving maps. For kernels $K_1$ and $K_2$ as in Definition~\ref{def:interface-contraction}, put
\[
 K_1'(u',x')=K_1(q_Uu',q_Xx'),\qquad
 K_2'(y',u')=K_2(q_Yy',q_Uu').
\]
Then
\begin{equation}
 \mathcal C_{U'}(K_2',K_1')(y',x')
    =\mathcal C_U(K_2,K_1)(q_Yy',q_Xx').
 \label{eq:refinement-gluing-square}
\end{equation}
Writing $J_X=q_X^*$, and similarly for the other channels, the individual refined operators satisfy
\[
 T_{K_1'}=J_UT_{K_1}J_X^*,\qquad
 T_{K_2'}=J_YT_{K_2}J_U^*.
\]
\end{proposition}

\begin{proof}
The adjoint $J_X^*$ is the weighted averaging map $(q_X)_!$. Substitution in~\eqref{eq:weighted-kernel-map} gives the two operator identities. Since $J_U^*J_U=I$, their product is $J_YT_{K_2}T_{K_1}J_X^*$, which is~\eqref{eq:refinement-gluing-square}. Equivalently, the equality follows by pushing the sum over $U'$ forward to $U$.
\end{proof}

\subsection{Realization by finite state sums}
\label{subsec:tensor-presentations}

A finite tensor network gives a configuration presentation as follows. Assign an independent configuration variable to every vertex port and every external port. Take $\Omega_D$ to be their product, $B_D$ to be the product over external ports, and $p_D$ to be coordinate restriction, all with product reference measures. The weight $w_D$ is the product of the vertex kernels and one identity kernel~\eqref{eq:weighted-identity-kernel} for every wire joining two ports. Summing the internal port variables identifies each connected pair with the correct normalization. Formula~\eqref{eq:boundary-density} therefore evaluates the tensor network, including identity wires. This presentation keeps the boundary projection surjective even when a kernel is supported on a proper subset of boundary configurations.

For example, let $G$ be a finite group with uniform measure. A chain with $n\geq1$ links has
\[
 \Omega_n=G^{n+1},\qquad B_n=G^2,
\qquad p_n(g_0,\ldots,g_n)=(g_n,g_0).
\]
For link kernels $K_1,\ldots,K_n$, choose
\[
 w_n(g_0,\ldots,g_n)=\prod_{j=1}^{n}K_j(g_j,g_{j-1}).
\]
Its boundary density is the kernel of $T_{K_n}\cdots T_{K_1}$. Forgetting intermediate group variables is a measure-preserving surjection and hence defines a comparison arrow in $\mathcal D$ in the coarse-to-fine direction. Proposition~\ref{prop:exact-finite-integration} identifies its exact coarse weight with the corresponding contracted kernel.

In this example, averaging over the internal variables implements the contraction~\eqref{eq:physical-kernel-contraction}. The same argument applies whenever the forgotten variables carry exactly the product measure used on the contracted interfaces.

\subsection{Linear comparison relations}
\label{subsec:auxiliary-relations}

Linear comparison relations can be imposed by taking a quotient of a direct sum. For a span of vector spaces
\[
 V_1\xleftarrow{\alpha_1}W\xrightarrow{\alpha_2}V_2,
\]
put
\[
 Q=(V_1\oplus V_2)/\operatorname{im}(\alpha_1,-\alpha_2).
\]
If $a_i:V_i\to\mathbb C$ satisfy $a_1\alpha_1=a_2\alpha_2$, then
\[
 [v_1,v_2]\longmapsto a_1(v_1)+a_2(v_2)
\]
is the unique functional on $Q$ with these restrictions. Indeed, the functional $(v_1,v_2)\mapsto a_1(v_1)+a_2(v_2)$ on the direct sum annihilates the relation space. Section~\ref{sec:kan} uses the same quotient construction for a diagram of linear comparisons. To impose gluing as well, the relation spaces must be stable under contraction with each possible partner.

\section{Finite-group gauge kernels and orthogonal truncation}
\label{sec:finite_group}

The flatness constraint in two-dimensional finite-group gauge theory gives an identity transfer operator. Changing the plaquette weight allows propagation between retained and discarded modes. We derive both operators with the same boundary measure.

\subsection{The lattice measure and boundary pairing}
\label{subsec:finite_group_measure}

Let $G$ be a finite group of order $q$. Throughout this section,
\begin{equation}
  \int_G f(g)\,dg:=\frac1q\sum_{g\in G}f(g),
  \qquad
  \Delta_G(g):=q\,\mathbf 1_{\{e\}}(g).
  \label{eq:finite_group_haar_convention}
\end{equation}
Thus $\int_G\Delta_G(g)f(g)\,dg=f(e)$. Convolution is defined by
\begin{equation}
  (f*g)(x):=\int_G f(xh^{-1})g(h)\,dh,
  \qquad
  f*\Delta_G=\Delta_G*f=f.
  \label{eq:finite_group_convolution}
\end{equation}
These conventions are standard in finite-group lattice gauge theory
\cite{BahrDittrichRyan2013FiniteGroups}.

Let $D$ be a finite cell decomposition of a compact oriented surface whose boundary $b$ may be empty. Faces have polygonal attaching maps, which may identify sides. Write $E_{\mathrm{int}}(D)$ and $E_b(D)$ for its internal and boundary edges. An oriented edge carries $g_e\in G$, with $g_{\bar e}=g_e^{-1}$ for the reversed edge. Traversing $e_1,\ldots,e_m$ gives $g_{e_m}\cdots g_{e_1}$. The oriented holonomy $H_f(g)$ around a face is thus defined up to conjugation by a change of starting vertex. Assign to each face a central function $w_f:G\to\mathbb C$. The choice $w_f=\Delta_G$ imposes flatness and gives the finite-group BF model. The boundary kernel is
\begin{equation}
  K_D(g_b)
  :=
  \int_{G^{E_{\mathrm{int}}(D)}}
       \prod_{f\in F(D)}w_f(H_f(g))
       \prod_{e\in E_{\mathrm{int}}(D)}dg_e.
  \label{eq:finite_group_boundary_kernel}
\end{equation}
All integrals in this expression use~\eqref{eq:finite_group_haar_convention}.
To obtain a presentation in $\mathcal D$ as in
Definition~\ref{def:configuration-presentation}, take
\[
  \Omega_D=G^{E(D)},\qquad B_D=G^{E_b(D)},\qquad
  p_D(g)=g|_{E_b(D)},\qquad
  w_D(g)=\prod_{f\in F(D)}w_f(H_f(g)),
\]
with product Haar measures $\lambda_D$ and $\nu_D$. Coordinate restriction
satisfies $(p_D)_*\lambda_D=\nu_D$, and its conditional boundary density
\eqref{eq:boundary-density} is exactly
\eqref{eq:finite_group_boundary_kernel}.

The extended boundary space and its gauge-invariant subspace are
\begin{equation}
  \mathcal K_b=L^2(G^{E_b(D)},dg_b),
  \qquad
  \mathcal H_b=\mathcal K_b^{G^{V_b(D)}}.
  \label{eq:finite_group_boundary_spaces}
\end{equation}
Here a vertex assignment $(k_v)$ acts by
$g_e\mapsto k_{t(e)}g_ek_{s(e)}^{-1}$, with the oriented product defining
$H_f$ chosen in the same convention. Centrality of the face weights and Haar invariance
imply that $K_D$ is gauge invariant. The associated linear amplitude is
\begin{equation}
  A_D(\psi):=\int_{G^{E_b(D)}}K_D(g_b)\psi(g_b)\,dg_b,
  \qquad \psi\in\mathcal H_b.
  \label{eq:finite_group_linear_amplitude}
\end{equation}
Here each boundary variable follows the induced orientation of its component. The Hilbert inner product on $\mathcal K_b$ is
$\langle\phi,\psi\rangle=\int\overline\phi\psi\,dg_b$.

\begin{proposition}[Gluing and subdivision]
\label{prop:finite_group_gluing_subdivision}
The kernels~\eqref{eq:finite_group_boundary_kernel} have the following
properties.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item Suppose $D=D_1\cup_I D_2$, where $I$ is a boundary edge subcomplex,
  the face interiors of $D_1$ and $D_2$ are disjoint, and the edges of $I$
become internal edges of $D$. Use the inherited face weights and induced orientations. Then
  \begin{equation}
    K_D(x,y)=
    \int_{G^{E(I)}}K_{D_1}(x,h)K_{D_2}(h^{-1},y)\,dh.
    \label{eq:finite_group_exact_gluing}
  \end{equation}
  The inverse is applied edgewise and records the opposite orientations of
  the two copies of $I$.
  \item Subdividing an internal edge leaves the kernel unchanged. A boundary
  edge subdivision induces the isometric pullback
  \begin{equation}
    j:\mathcal H_b\longrightarrow\mathcal H_{b'},
    \qquad j\psi=\psi\circ\pi,
    \label{eq:finite_group_boundary_embedding}
  \end{equation}
  where $\pi$ multiplies the new holonomies in their oriented order. Under
  this subdivision, $K_{D'}=K_D\circ\pi$ and
  $A_{D'}j=A_D$.
  \item In the BF case $w_f=\Delta_G$, replacing any face by a finite cell
  decomposition of its characteristic disk relative to its boundary
  preserves the boundary kernel.
  Consequently, the BF amplitudes are cylindrically consistent under finite
  compositions of these subdivisions and obey
 \eqref{eq:finite_group_exact_gluing} on every admissible iterated gluing.
\end{enumerate}
\end{proposition}

\begin{proof}
For \textup{(i)}, the internal edges of the glued complex form the disjoint
union of the internal edges of the two pieces and the identified interface
edges. Substituting~\eqref{eq:finite_group_boundary_kernel} on the right-hand
side of~\eqref{eq:finite_group_exact_gluing} therefore gives exactly the
integral defining $K_D$. This is a finite Fubini identity. Interface vertices,
including endpoints that remain on the external boundary, introduce no
additional factor in this edge-measure convention. The identity holds for the
extended edge kernels and remains valid upon restriction to gauge-invariant
external states.

For \textup{(ii)}, normalized Haar measure satisfies
\begin{equation}
  \int_{G^2}F(g_2g_1)\,dg_1\,dg_2=\int_GF(g)\,dg.
  \label{eq:finite_group_edge_subdivision_identity}
\end{equation}
Apply this identity to the subdivided internal edge. On the boundary, the
same identity applied to $|\psi|^2$ proves that $j$ is isometric. New vertex
gauge transformations cancel inside $g_2g_1$, so $j$ preserves the
gauge-invariant subspaces. The identity applied to $K_D\psi$ gives
$A_{D'}j=A_D$.

For \textup{(iii)}, consider a cellulated disk with fixed boundary edge
holonomies and let $H$ denote their oriented product. Flat internal
assignments exist precisely when $H=e$. In that case their number is
$q^{V_{\mathrm{int}}}$. Indeed, fix the group frame at one boundary vertex.
Flatness on a disk expresses every edge holonomy through vertex frames.
The remaining boundary frames are determined by the prescribed boundary
holonomies, and the internal vertex frames are independent choices in $G$.
Every flat internal assignment is obtained uniquely in this way. Hence the
BF kernel on the disk equals
\begin{equation}
  q^{F-E_{\mathrm{int}}+V_{\mathrm{int}}}
  \mathbf 1_{\{H=e\}}
  =q\,\mathbf 1_{\{H=e\}}
  =\Delta_G(H).
  \label{eq:finite_group_disk_count}
\end{equation}
The middle equality follows from the Euler relation for a disk, since its
boundary has equally many vertices and edges. This is the kernel of the
unsubdivided face. The identity holds before any identifications among the
boundary sides and therefore also after substituting the identifications
in a face attaching map. Replacing faces one at a time proves subdivision
invariance. Repeated finite integration proves the assertion for iterated
gluings.
\end{proof}

For a weighted face, the corresponding elementary blocking identity is
\begin{equation}
  \int_G w_1(Ah)w_2(h^{-1}B)\,dh
  =(w_1*w_2)(AB).
  \label{eq:finite_group_face_blocking}
\end{equation}
To verify the formula, set $k=h^{-1}B$, so that $Ah=ABk^{-1}$, and use
Haar invariance. Thus subdivision of a face
with weight $w$ into two weighted faces is exact when
$w=w_1*w_2$. Inserting a BF face corresponds to multiplication by the
convolution unit $\Delta_G$.

\begin{remark}[Closed-surface normalization]
\label{rem:finite_group_euler_normalization}
For a connected closed surface $\Sigma$, choose a rooted spanning tree of the one-skeleton. Its $V-1$ edge variables are free. A unique vertex gauge transformation fixed at the root sets them all to the identity. The remaining edges generate $\pi_1(\Sigma)$ with relations supplied by the face boundaries. Thus the number of flat assignments is $q^{V-1}|\operatorname{Hom}(\pi_1(\Sigma),G)|$. Multiplication by $q^{F-E}$ in~\eqref{eq:finite_group_boundary_kernel} gives
\begin{equation}
  Z_\Sigma
  =q^{\chi(\Sigma)-1}
    |\operatorname{Hom}(\pi_1(\Sigma),G)|
  =q^{\chi(\Sigma)}Z^{\mathrm{grpd}}_\Sigma,
  \label{eq:finite_group_groupoid_normalization}
\end{equation}
where $Z^{\mathrm{grpd}}_\Sigma$ denotes the groupoid cardinality of flat $G$-bundles. Changing the frame at the root acts by conjugation on the homomorphisms. Each orbit contributes the reciprocal of its stabilizer order \cite[Eq.~(2.1)]{FreedQuinn1993}. By orbit--stabilizer the sum of these contributions is $|\operatorname{Hom}(\pi_1(\Sigma),G)|/q$. For example, gluing two BF disks gives $Z_{S^2}=\int_G\Delta_G(h)\Delta_G(h^{-1})\,dh=q$, whereas
$Z^{\mathrm{grpd}}_{S^2}=q^{-1}$.
\end{remark}

\subsection{Annular kernels and exact blocking}
\label{subsec:finite_group_annular_kernels}

Let $y,z$ be the holonomies of the two boundary circles of an annulus in their induced orientations. For a radial edge variable $t$ and a central plaquette weight $w$, the boundary density is
\[
 \widetilde K_w(y,z)=\int_G w(ytzt^{-1})\,dt.
\]
An incoming state uses the opposite orientation, so its argument is $x=z^{-1}$. In operator coordinates this gives
\begin{equation}
 K_w(y,x)=\widetilde K_w(y,x^{-1})=\int_G w(ytx^{-1}t^{-1})\,dt.
  \label{eq:finite_group_annulus_kernel}
\end{equation}
The boundary Hilbert space is the space of class functions
$\mathcal H=L^2(G,dg)^{\operatorname{Ad}G}$. Integrating
\eqref{eq:finite_group_annulus_kernel} against $f\in\mathcal H$ gives
\begin{equation}
  (T_wf)(y)
  =\int_Gw(yx^{-1})f(x)\,dx.
  \label{eq:finite_group_transfer_operator}
\end{equation}
Indeed, the change of variable $x\mapsto txt^{-1}$ removes $t$, and $f$ is
invariant under that change. For an abelian group every function is a class
function and $K_w(y,x)=w(yx^{-1})$.

In the boundary coordinates of~\eqref{eq:finite_group_exact_gluing}, the integral for two annuli is
\[
 \int_G \widetilde K_{w_2}(y,h^{-1})\widetilde K_{w_1}(h,x^{-1})\,dh
   =\int_G K_{w_2}(y,h) K_{w_1}(h,x)\,dh .
\]
The right side is ordinary kernel composition. By convolution,
\begin{equation}
  T_{w_2}T_{w_1}=T_{w_2*w_1},
  \qquad
  T_{\Delta_G}=I_{\mathcal H}.
  \label{eq:finite_group_transfer_composition}
\end{equation}
A strip of $n$ identical plaquettes therefore has transfer operator $T_w^n=T_{w^{*n}}$. Suppose $w$ is real, $w(g^{-1})=w(g)$, $w\ge0$ and $\int_G w\,dg=1$. The kernel in~\eqref{eq:finite_group_transfer_operator} is then symmetric, preserves nonnegative functions and fixes the unit vector $\mathbf1$. Jensen's inequality followed by Haar invariance gives $\|T_w f\|_2\le\|f\|_2$. Such a self-adjoint Markov contraction can have negative eigenvalues.

\subsection{A two-mode orthogonal truncation}
\label{subsec:finite_group_two_mode_truncation}

Let $G=\mathbb Z_2\times\mathbb Z_2$, with characters
\[
  \chi_1(x,y)=(-1)^x,
  \qquad
  \chi_2(x,y)=(-1)^y,
  \qquad
  \chi_{12}=\chi_1\chi_2.
\]
The four functions $\mathbf 1,\chi_1,\chi_2,\chi_{12}$ are an orthonormal
basis of $\mathcal H=L^2(G,dg)$. Consider the plaquette weight
\begin{equation}
  w_{\alpha,\beta}
  =\mathbf 1+\alpha\chi_1+\beta\chi_2,
  \qquad
  \alpha,\beta\in\mathbb R,
  \quad |\alpha|+|\beta|<1.
  \label{eq:finite_group_two_parameter_weight}
\end{equation}
This weight is strictly positive and has Haar integral one. Character
orthogonality gives
\begin{equation}
  T_w\mathbf 1=\mathbf 1,
  \qquad T_w\chi_1=\alpha\chi_1,
  \qquad T_w\chi_2=\beta\chi_2,
  \qquad T_w\chi_{12}=0.
  \label{eq:finite_group_transfer_spectrum}
\end{equation}

Set
\begin{equation}
  u=\frac{\chi_1+\chi_2}{\sqrt2},
  \qquad
  v=\frac{\chi_1-\chi_2}{\sqrt2},
  \qquad
  s:\mathbb C^2\longrightarrow\mathcal H,
  \quad se_0=\mathbf 1,\quad se_1=u.
  \label{eq:finite_group_retention_isometry}
\end{equation}
We use the standard basis $e_0,e_1$ in $\mathbb C^2$. The range of $s$
is the span of two orthonormal modes. Section~\ref{subsec:partition} relates
it to pullback along a map of probability spaces. The discarded modes
are $v$ and $\chi_{12}$. Writing
$m=(\alpha+\beta)/2$ and $\ell=(\alpha-\beta)/2$, one obtains
\begin{equation}
  T_wu=mu+\ell v,
  \qquad
  T_wv=\ell u+mv.
  \label{eq:finite_group_retained_discarded_mixing}
\end{equation}
The compressed strip amplitudes are
\begin{equation}
  S_n:=s^*T_w^ns
  =\begin{pmatrix}
      1&0\\[1mm]
      0&\dfrac{\alpha^n+\beta^n}{2}
    \end{pmatrix},
  \qquad n\geq1,
  \quad S_0=I_{\mathbb C^2}.
  \label{eq:finite_group_compressed_powers}
\end{equation}

The two-step comparison is consequently
\begin{equation}
  \Delta=S_2-S_1^2
  =\frac{(\alpha-\beta)^2}{4}
    |e_1\rangle\langle e_1|,
  \qquad
  \delta_{\mathrm{op}}=\delta_{\mathrm{HS}}
  =\frac{(\alpha-\beta)^2}{4}.
  \label{eq:finite_group_two_step_defect}
\end{equation}
The discarded component $\ell v$ of $T_wu$ contributes $\ell^2u$ after the next plaquette. The intermediate projection in $S_1^2$ removes precisely this term.

\begin{proposition}[Matched positive models with different defects]
\label{prop:finite_group_matched_positive_models}
Let $T^A$ and $T^B$ have parameters $(\alpha,\beta)=(3/8,1/8)$ and
$(1/4,1/4)$, respectively, and use the same isometry
\eqref{eq:finite_group_retention_isometry}. Both are positive semidefinite
Markov contractions, and
\begin{equation}
  S_1^A=S_1^B=\operatorname{diag}(1,1/4),\qquad
  \Delta^A=\frac1{64}|e_1\rangle\langle e_1|,\qquad
  \Delta^B=0.
  \label{eq:finite_group_matched_positive_models}
\end{equation}
Their one-step matrix elements agree for every pair of retained states. Their two-step matrix elements on $e_1$ differ by $1/64$.
\end{proposition}

\begin{proof}
The spectra in~\eqref{eq:finite_group_transfer_spectrum} lie in $[0,1]$.
Equations~\eqref{eq:finite_group_compressed_powers} and
\eqref{eq:finite_group_two_step_defect} give the stated identities and
$\langle e_1,S_2^Ae_1\rangle=5/64$,
$\langle e_1,S_2^Be_1\rangle=1/16$.
\end{proof}

\subsection{A fixed retained operator with nonzero blocking defect}
\label{subsec:finite_group_fixed_retained_operator}

Choose $\alpha=a$, $\beta=-a$, where $0<a<1/2$. Then
\begin{equation}
  w=\mathbf 1+a\chi_1-a\chi_2>0,
  \qquad
  T_wu=av,
  \qquad
  T_wv=au.
  \label{eq:finite_group_fixed_example_weight}
\end{equation}
The one-step compression is
\begin{equation}
  S_1=\begin{pmatrix}1&0\\0&0\end{pmatrix},
  \qquad S_1^2=S_1.
  \label{eq:finite_group_retained_fixed_point}
\end{equation}
Thus repeated composition leaves $S_1$ unchanged. Exact integration of two microscopic plaquettes, followed by the same orthogonal compression, gives
\begin{equation}
  w*w=\mathbf 1+a^2\chi_1+a^2\chi_2,
  \qquad
  S_2=\begin{pmatrix}1&0\\0&a^2\end{pmatrix},
  \qquad
  \delta_{\mathrm{op}}=\delta_{\mathrm{HS}}=a^2.
  \label{eq:finite_group_fixed_point_defect}
\end{equation}
The vacuum normalization remains $\langle e_0,S_ne_0\rangle=1$ at every length. The nonzero defect is detected by the
retained boundary state $e_1$, since
$\langle e_1,S_2e_1\rangle=a^2$ while
$\langle e_1,S_1^2e_1\rangle=0$.

All binary comparisons can be evaluated explicitly. For positive integers
$m,n$, let $R_{m,n}=S_{m+n}-S_mS_n$. Formula
\eqref{eq:finite_group_compressed_powers} gives
\begin{equation}
  R_{m,n}
  =\begin{cases}
     a^{m+n}|e_1\rangle\langle e_1|,
       &\text{if $m$ and $n$ are both odd},\\
     0,&\text{otherwise}.
    \end{cases}
  \label{eq:finite_group_all_binary_defects}
\end{equation}
More generally, for a composition of $n$, the defect vanishes when $n$ is odd or every block length is even. In the remaining case it equals $a^n|e_1\rangle\langle e_1|$. Indeed, the second diagonal entry of a block of length $j$ is $a^j$ for even $j$ and zero for odd $j$.

At $a=1/4$, order the holonomies as $(0,0),(0,1),(1,0),(1,1)$.
The local weight has values $(1,3/2,1/2,1)$, and the transfer and projection
matrices in value coordinates are
\begin{equation}
  T_w=\frac18
  \begin{pmatrix}
    2&3&1&2\\
    3&2&2&1\\
    1&2&2&3\\
    2&1&3&2
  \end{pmatrix},
  \qquad
  P=\frac14
  \begin{pmatrix}
    3&1&1&-1\\
    1&1&1&1\\
    1&1&1&1\\
    -1&1&1&3
  \end{pmatrix}.
  \label{eq:finite_group_rational_matrices}
\end{equation}
The inner product on these coordinates is one quarter of the Euclidean
inner product. Direct multiplication checks $P=P^*=P^2$,
$S_1=\operatorname{diag}(1,0)$, and
$S_2=\operatorname{diag}(1,1/16)$. Both defect norms therefore equal $1/16$.

The plaquette weight is pointwise positive, and $T_w$ is a Markov operator with eigenvalue $-a$. Positive semidefinite transfer operators satisfy an additional restriction at an idempotent compression.

\begin{proposition}[Positive transfer operators at a retained fixed point]
\label{prop:positive_transfer_retained_fixed_point}
Let $0\leq T\leq I$ be an operator on a finite-dimensional Hilbert space,
let $s$ be an isometry, and set $P=ss^*$ and $K=s^*Ts$. If $K^2=K$, then
\begin{equation}
  (I-P)Ts=0,
  \qquad
  s^*T^ns=K^n \quad\text{for every }n\geq0.
  \label{eq:positive_transfer_no_leakage}
\end{equation}
\end{proposition}

\begin{proof}
Identity~\eqref{eq:two_step_leakage} and $T^2\leq T$ imply
\[
  0\leq s^*T(I-P)Ts
   =s^*T^2s-K^2
   \leq K-K^2=0.
\]
Thus $(I-P)Ts=0$. Since $PTs=sK$, this gives $Ts=sK$. Iteration proves the second identity.
\end{proof}

In particular, every subspace is invariant for the BF transfer $T_{\Delta_G}=I$. The negative eigenvalue $-a$ of the transfer for~\eqref{eq:finite_group_fixed_example_weight} permits the cancellation that makes $S_1$ idempotent despite a nonzero defect.

\subsection{Independent channels}

\begin{proposition}[Independent interface channels]
\label{prop:finite_group_parallel_channels}
For $k\geq1$ independent copies of
\eqref{eq:finite_group_fixed_example_weight}, set
$T^{(k)}=T_w^{\otimes k}$ and $s^{(k)}=s^{\otimes k}$, with product Haar
measure and product plaquette weight. The retained dimension is $2^k$,
$S_n^{(k)}=S_n^{\otimes k}$, and $S_1^{(k)}$ is idempotent.
The two-step defect $\Delta^{(k)}=S_2^{(k)}-(S_1^{(k)})^2$ satisfies
\begin{equation}
  \|\Delta^{(k)}\|_{\mathrm{op}}=a^2,
  \qquad
  \|\Delta^{(k)}\|_{\mathrm{HS}}
    =\sqrt{(1+a^4)^k-1}.
  \label{eq:finite_group_parallel_defect_norms}
\end{equation}
\end{proposition}

\begin{proof}
Tensor factorization gives $S_n^{(k)}=S_n^{\otimes k}$.
The all-vacuum vector has defect eigenvalue zero. A tensor basis vector
with $r\geq1$ factors equal to $e_1$ has eigenvalue $a^{2r}$, of
multiplicity $\binom{k}{r}$. Since $0<a<1/2$, the largest eigenvalue is
$a^2$, while the squared Hilbert--Schmidt norm is
$\sum_{r=1}^k\binom{k}{r}a^{4r}=(1+a^4)^k-1$.
\end{proof}

For fixed $a$, the operator norm of the defect is independent of $k$ and $S_1^{(k)}$ is idempotent for every $k$. The Hilbert--Schmidt norm grows with the multiplicities of the nonzero modes.

\subsection{Optimality within finite-group gauge theory}

The scalar limits in Corollary~\ref{cor:geometric} can be realized with a vacuum mode, strictly positive plaquette weights and positive semidefinite transfer operators.

\begin{proposition}\label{prop:gauge-sharp}
Fix $n\ge1$, $0<\rho\le1$, $K\subseteq L\subseteq\{1,\ldots,n-1\}$ and $1\le p\le\infty$. For the group
$\mathbb Z_2\times\mathbb Z_2$, the supremum of $\|F_K-F_L\|_p/\delta_p$
over strictly positive normalized weights with $0\le T_w\le I$ and
orthogonal compressions retaining $\mathbf 1$ with $\|D\|_{\mathrm{op}}\le\rho$ and
$\delta_p>0$ is $d_\rho(K,L)$.
\end{proposition}

\begin{proof}
The upper bound is~\eqref{eq:weighted-distance}. For $0<\rho<1$ and small $\varepsilon>0$ choose
\[
 \lambda_1=1-\varepsilon^4,\qquad
 \lambda_2=\rho-\frac{\varepsilon^2}{1-\rho}-\varepsilon^4,\qquad
 w=(1+\lambda_1\chi_1)(1+\lambda_2\chi_2).
\]
Both parameters lie in $(0,1)$. The weight is strictly positive and has mean one. Its transfer eigenvalues in the character basis are $1,\lambda_1,\lambda_2,\lambda_1\lambda_2$. For $\tan\theta=\varepsilon/(1-\rho)$ put
\[
 u_\varepsilon=\cos\theta\,\chi_1-\sin\theta\,\chi_2,\qquad
 v_\varepsilon=\sin\theta\,\chi_1+\cos\theta\,\chi_2.
\]
Retain $\mathbf1,u_\varepsilon$ and discard $v_\varepsilon,\chi_{12}$.
In the basis $(u_\varepsilon,v_\varepsilon)$ the two-mode restriction is
\[
 \begin{pmatrix}
 1-\varepsilon^2/(1-\rho)&\varepsilon\\
 \varepsilon&\rho
 \end{pmatrix}-\varepsilon^4 I.
\]
The discarded block has eigenvalues $\rho-\varepsilon^4$ and $\lambda_1\lambda_2$, both less than $\rho$, and $\delta_p=\varepsilon^2$. The vacuum contributes zero to the difference. In the other retained mode each first return has coefficient $\varepsilon^2(\rho-\varepsilon^4)^{j-i-1}$, and all exterior factors tend to one. Theorem~\ref{thm:two-cuts} gives the required limit since all contributing signs are positive. For $\rho=1$ take the supremum first for each smaller $\rho$ and use continuity of the finite sum $d_\rho(K,L)$ at one.
\end{proof}

\subsection{Projections induced by partitions}\label{subsec:partition}

Let $\mathcal B$ be a partition of $G$ into unions of conjugacy classes.
Give each cell $C$ mass $|C|/|G|$. Pullback along $g\mapsto C(g)$ embeds
$L^2(\mathcal B)$ isometrically in $\mathcal H$. Its range consists of
the functions constant on each cell. The orthogonal projection averages
over each cell, so it is a conditional expectation.

For a self-adjoint Markov transfer $T_w$, the condition $\Delta=0$
is equivalent to strong lumpability with respect to $\mathcal B$
\cite[Theorem~6.3.2]{KemenySnell1976}. Indeed, by~\eqref{eq:two_step_leakage}
it is equivalent to invariance of this range. Testing invariance on the
indicators of the cells $C'$ gives precisely the requirement that
\[
 (T_w\mathbf 1_{C'})(y)=\int_{C'}w(yx^{-1})\,dx
\]
be constant for $y$ in each cell $C$. For a quotient homomorphism $\pi:G\twoheadrightarrow G'$, consider
the partition into preimages of the conjugacy classes of $G'$.
Its range is invariant. Indeed, for a class function $f$ on $G'$,
\[
 T_w(f\circ \pi)(y)=\int_G w(g)f(\pi(g)^{-1}\pi(y))\,dg
\]
depends only on $\pi(y)$ and is a class function there by centrality of $w$.

The projection in~\eqref{eq:finite_group_rational_matrices} has a negative
entry and therefore cannot average over cells. The observable $u$
in~\eqref{eq:finite_group_retention_isometry} takes three values.
The corresponding level sets have masses $1/4,1/2,1/4$. Since $u^2=\mathbf1+\chi_{12}$, the three orthonormal functions
$\mathbf1,u,\chi_{12}$ form a basis for the functions constant on these sets.
Only $v$ is discarded. For the weights in~\eqref{eq:finite_group_two_parameter_weight},
$T_w\chi_{12}=0$. The partition therefore appends a zero block to each
$S_j$ for $j\ge1$ and to each subdivision difference, leaving its
Schatten norms unchanged. In particular,
the two models of Proposition~\ref{prop:finite_group_matched_positive_models}
still agree at one step and differ at two steps.

\begin{proposition}[A strict bound for a fixed retained space]\label{prop:fixed-gap}
Fix a finite-dimensional Hilbert space $\mathcal H$, an isometry
$s:V\to\mathcal H$ and $0<\rho<1$. Let $\mathscr F$ be a pairwise
commuting family of operators $0\le T\le I$ with
$\|QT|_{Q\mathcal H}\|_{\mathrm{op}}\le\rho$. There is a constant
$0\le\kappa<1$ such that for all $T\in\mathscr F$, $n\ge3$, cut sets
$K,L$ and $1\le p\le\infty$,
\begin{equation}
 \|F_K-F_L\|_p\le
 \bigl(d_\rho(K,L)-(1-\kappa)|K\mathbin{\triangle}L|\bigr)\delta_p .
 \label{eq:gap}
\end{equation}
\end{proposition}
\begin{proof}
If every member satisfies $QTs=0$, take $\kappa=0$. Otherwise we claim that uniformly for $T\in\mathscr F$ with $B=QTs\ne0$ and for $1\le p\le\infty$,
\begin{equation}
 \|TsX^*\|_{2p}\le\kappa<1,\qquad X=B/\|B\|_{2p}.
 \label{eq:strict-side}
\end{equation}
If this fails, take a sequence for which the left side tends to one.
Both $\|T_l\|_{\mathrm{op}}$ and $\|X_l\|_{\mathrm{op}}$ are at most one. By finite dimensionality, pass to a subsequence with $T_l\to T_*$,
$X_l\to X_*$ and $1/p_l\to 1/p_*$. The Schatten norms are jointly continuous in the matrix and the reciprocal exponent, including at
$p_*=\infty$, by the comparison of the maximum and the $\ell^q$ norm
of a finite list. Thus $\|X_*\|_{2p_*}=\|T_*s(X_*)^*\|_{2p_*}=1$.

Let $E=\{x\in V:T_*sx=sx\}$. We claim that $X_*E=0$. If $QT_*s\ne0$,
this follows by normalization. Otherwise $sV$ reduces $T_*$ and the
discarded block has norm at most $\rho<1$. Hence $\ker(I-T_*)=sE$.
Each $T_l$ commutes with $T_*$ by passage to the limit, so it preserves
$sE$ and $X_lE=0$. This proves the claim even when $\|B_l\|_{2p_l}\to0$.
Since $0\le T_*\le I$, equality $\|T_*sx\|=\|x\|$ holds only on $E$.
Consequently $T_*s$ has norm strictly below one on $E^\perp$,
which contains the range of $(X_*)^*$. This contradicts the norm equalities.

For $m\ge1$, $\|S_m X^*\|_{2p}\le\|TsX^*\|_{2p}$ by contractivity.
In the signed sum of Theorem~\ref{thm:two-cuts},
the adjacent pairs are exactly $(c,c+1)$ for $c\in K\mathbin{\triangle}L$.
Each contributes a term of the form $\pm U B^*B W$, with $U,W$ products
of compressed powers whose lengths sum to $n-2$. At least one side
contains a factor of positive length. Apply~\eqref{eq:strict-side}
on that side, taking adjoints if necessary. H\"older's inequality gives
$\|U B^*B W\|_p\le\kappa\|B\|_{2p}^2$. Keeping the geometric estimate
for the other pairs gives~\eqref{eq:gap}. When $B=0$ both sides vanish.
\end{proof}

Central convolutions commute since their weights belong to the center of the group algebra. For fixed $G$ and $0<\rho<1$, take the maximum
of the finitely many constants over all partitions into unions of conjugacy
classes. This gives a single $\kappa<1$ for the positive semidefinite
Markov convolutions $T_w$ with central $w$ and the stated bound on $D$.

Strict positivity of the weight alone is insufficient. On the same
three cells as above, take $w=(1+a\chi_1)(1-a\chi_2)$ with $0<a<1$.
Then $T_wu=av$, $T_wv=au$, $T_w\chi_{12}=-a^2\chi_{12}$,
$D=0$ and $\delta_p=a^2$. At $n=4$ take $K=\{2\}$ and $L=\{1,2\}$.
In the basis $\mathbf1,u,\chi_{12}$ we obtain
\[
 F_K-F_L=S_2(S_2-S_1^2)=\operatorname{diag}(0,a^4,0).
\]
Thus the ratio tends to $d_\rho(K,L)=1$ as $a\uparrow1$, even at fixed
$0<\rho<1$.

For $n=2$ the only nontrivial difference is $\Delta$ up to sign.
At $\rho=0$, $0\le T\le I$ forces $B=0$ since the discarded diagonal block
of $T^2\le T$ gives $BB^*+D^2\le D$. At $\rho=1$ choose a partition and a positive semidefinite central
convolution $T_0$ with strictly positive normalized weight such that
$B_0=QT_0s\ne0$, for instance the three cells above with
$(\alpha,\beta)=(3/8,1/8)$. For $0<\varepsilon<1$ and
$T=(1-\varepsilon)I+\varepsilon T_0$ we have $B=\varepsilon B_0$,
$D\to I$ on the discarded space and $S_m\to I$ for fixed $m$.
For nested cuts, every term of the sum in Theorem~\ref{thm:two-cuts} divided by
$\varepsilon^2$ tends, up to a common sign, to $B_0^*B_0$.
The ratio $\|F_K-F_L\|_p/\delta_p$ therefore tends to $d_1(K,L)$.

\begin{proposition}[Binary partitions]\label{prop:binary-partition}
Fix $n\ge1$, $0<\rho\le1$, $K\subseteq L\subseteq\{1,\ldots,n-1\}$ and $1\le p\le\infty$. The
supremum in Proposition~\ref{prop:gauge-sharp} remains $d_\rho(K,L)$
if the group may vary and the retained functions are constant on the
cells of a partition into two sets of equal size.
\end{proposition}
\begin{proof}
On $G_N=\mathbb Z_2\times\mathbb Z_N$, $N>5/\rho$, set
\[
 \chi(x,y)=(-1)^x,\qquad u(x,y)=\chi(x,y)(1-2\cdot\mathbf 1_{\{0\}}(y)).
\]
The two level sets of $u$ have equal mass. In the retained space use
the orthonormal basis $\mathbf1,u$. Put
\[
 \lambda=1-1/N,\quad \gamma=\rho-5/N,\qquad
 w=(1-\gamma)\mathbf1+(\lambda-\gamma)\chi+\gamma\Delta_{G_N}.
\]
Then $\int w=1$ and $w\ge1-\lambda>0$. Convolution has eigenvalues
$1$ on $\mathbf1$, $\lambda$ on $\chi$ and $\gamma$ on their orthogonal
complement. Write $c=\langle u,\chi\rangle=1-2/N$,
$t=(1-c^2)^{1/2}$ and $v=(\chi-cu)/t$. On the plane spanned by $u,v$,
the transfer is $\gamma I+(\lambda-\gamma)\chi\chi^*$, where
$\chi\chi^*$ denotes the projection onto $\chi$. Thus
\[
 b=\langle v,T_wu\rangle=ct(\lambda-\gamma)>0,\qquad
 Dv=r_Nv,\qquad r_N=\gamma+(\lambda-\gamma)t^2<\rho ,
\]
since $t^2<4/N$. The other discarded eigenvalues are $\gamma$.
In these retained coordinates,
\[
 S_m=\operatorname{diag}(1,c^2\lambda^m+t^2\gamma^m),\quad
 E_{j,i}=\operatorname{diag}(0,b^2r_N^{j-i-1}),\quad \delta_p=b^2 .
\]
For each fixed $m$, $S_m\to I$ and $r_N\to\rho$. Dividing the identity in Theorem~\ref{thm:two-cuts} by $b^2$ and using $K\subseteq L$ gives
the limit $\operatorname{diag}(0,d_\rho(K,L))$ for $(F_K-F_L)/b^2$.
The upper bound follows from Corollary~\ref{cor:geometric}.
\end{proof}

\section{Error estimates for finite comparison diagrams}
\label{sec:quantitative_consistency}

A strip orders its contractions along a single direction. On a general finite complex several subregions may be joined before a boundary is closed. We first propagate local errors through such an assembly. We then treat the separate problem of finding the nearest amplitudes that satisfy prescribed linear comparisons. We use fixed norms and normalizations. Unless specified otherwise, the spaces in this section are finite-dimensional Hilbert spaces.

\subsection{Interface contractions and assembly trees}
\label{subsec:assembly_estimates}

For $f\in L^2(X\times I)$ and $g\in L^2(I\times Y)$ on finite probability spaces, write
\begin{equation}
 \mathcal C_I(f,g)(x,y)
   =\int_I f(x,h)g(h,y)\,d\nu_I(h).
 \label{eq:normalized_kernel_contraction}
\end{equation}
On a finite group, $\nu_I$ is normalized counting measure. Reversing the
interface orientation replaces one argument by $h^{-1}$ and preserves the
norm.

\begin{lemma}[Norm of interface contraction]
\label{lem:haar_kernel_contraction}
The contraction~\eqref{eq:normalized_kernel_contraction} satisfies
\begin{equation}
 \|\mathcal C_I(f,g)\|_{L^2(X\times Y)}
 \leq\|f\|_{L^2(X\times I)}\|g\|_{L^2(I\times Y)}.
 \label{eq:haar_contraction_bound}
\end{equation}
The constant one is optimal.
\end{lemma}

\begin{proof}
For each $(x,y)$, the Cauchy--Schwarz inequality on $I$ bounds $|\mathcal C_I(f,g)(x,y)|^2$ by
\[
 \left(\int_I|f(x,h)|^2\,d\nu_I(h)\right)
 \left(\int_I|g(h,y)|^2\,d\nu_I(h)\right).
\]
Integrating over $x,y$ gives the product of the squared norms. Constant
unit kernels give equality.
\end{proof}

Kernel $L^2$ norms in this convention equal the Hilbert--Schmidt norms of the
associated integral operators. Indeed, in the orthonormal bases of
point indicators divided by the square roots of their masses, the matrix
entry of a kernel $K(y,x)$ is $\sqrt{\nu_Y(y)\nu_X(x)}K(y,x)$.
Thus the $p=2$ case of
Theorem~\ref{thm:compression_schedules} applies directly to kernel errors.
Kernel norms depend on the boundary spaces. For example, the identity kernel on a finite set of size $d$ has
$L^2$ norm $\sqrt d$. If an operation closes a free tensor channel of positive dimension by the
ordinary partial trace, its operator norm between Hilbert--Schmidt spaces is $\sqrt d$ for
a channel of dimension $d$. Indeed, the Hilbert--Schmidt adjoint of the partial trace is $X\mapsto X\otimes I_d$, whose norm is $\sqrt d$. In particular, the difference in~\eqref{eq:typed-diamond-residual} satisfies
\[
 \|R_{\diamond}\|_{\mathrm{HS}}\le\sqrt{\dim H(U)}\,\|ba-dc\|_{\mathrm{HS}}.
\]

Let $\mathcal T$ be a finite rooted ordered tree in which each internal vertex has one or two children. Associate a normed space $E_v$ to each vertex. At a binary vertex $v$
with children $v_1,v_2$, let $\beta_v\ge0$ and let $\mathcal C_v$ be a bilinear map satisfying
\[
 \mathcal C_v:E_{v_1}\times E_{v_2}\to E_v,
 \qquad
 \|\mathcal C_v(x,y)\|\leq\beta_v\|x\|\|y\|.
\]
A unary vertex has a bounded linear map $L_v:E_{v_1}\to E_v$. It represents a refinement comparison or a fixed linear boundary operation. Let $k_v\in E_v$
be the prescribed amplitude data. Starting from specified leaf data
$\widehat k_v$, recursively construct $\widehat k_v$ at internal vertices
using the same $\mathcal C_v$ or $L_v$. Define local residuals by
\[
 r_v=
 \begin{cases}
 k_v-\widehat k_v,&v\text{ a leaf},\\
 k_v-L_vk_{v_1},&v\text{ unary},\\
 k_v-\mathcal C_v(k_{v_1},k_{v_2}),&v\text{ binary}.
 \end{cases}
\]
For a binary vertex $r_v$ measures the gluing error. A unary vertex that restricts a fine amplitude along $H(r)$ has $r_v=A_D-A_{D'}H(r)=-R_r(A)$ for $r:D\to D'$.

\begin{theorem}[Propagation through an assembly tree]
\label{thm:assembly_error}
Put $M_v=\max\{\|k_v\|,\|\widehat k_v\|\}$. Assign each edge from a parent $v$ to its child $v_i$ the weight
\[
 w(v,v_i)=
 \begin{cases}
 \|L_v\| &\text{if $v$ has one child},\\
 \beta_vM_{v_{3-i}} &\text{if $v$ has two children}.
 \end{cases}
\]
Let $W(v)$ be the product of these weights along the unique path from $v$ to
the root $o$, with $W(o)=1$. Then
\begin{equation}
 \|k_o-\widehat k_o\|
 \leq\sum_{v\in\mathcal T}W(v)\|r_v\|.
 \label{eq:assembly_weighted_error}
\end{equation}
Suppose the leaf data agree and $\|r_v\|\le\varepsilon$ at all internal vertices.
Let $N$ count the leaves, $p$ the unary vertices and $h$ the maximum number
of edges on a path to the root. Then
\begin{equation}
 \|k_o-\widehat k_o\|\leq(N-1+p)q^h\varepsilon,\qquad
 q=\max\bigl(\{1\}\cup\{w(v,u):u\text{ is a child of }v\}\bigr).
 \label{eq:assembly_uniform_error}
\end{equation}
\end{theorem}

\begin{proof}
Set $e_v=\|k_v-\widehat k_v\|$. At a unary vertex,
$e_v\leq\|r_v\|+\|L_v\|e_{v_1}$. At a binary vertex, bilinearity gives
\begin{align*}
 k_v-\widehat k_v
  ={}&r_v+\mathcal C_v(k_{v_1}-\widehat k_{v_1},k_{v_2})\\
     &+\mathcal C_v(\widehat k_{v_1},k_{v_2}-\widehat k_{v_2}).
\end{align*}
Hence
$e_v\leq\|r_v\|+\beta_vM_{v_2}e_{v_1}+\beta_vM_{v_1}e_{v_2}$.
Expanding these inequalities down the finite tree proves
\eqref{eq:assembly_weighted_error}. A tree with $N$ leaves and $p$ unary
vertices has $N-1+p$ internal vertices, and each path weight is at most
$q^h$, proving~\eqref{eq:assembly_uniform_error}.
\end{proof}

The reconstructed norms in $M_v$ can be bounded recursively from the leaf
norms and the displayed operator bounds. If all $M_v$, including those at the leaves, and all $\|L_v\|$ and $\beta_v$ are at most one,~\eqref{eq:assembly_uniform_error} becomes
$(N-1+p)\varepsilon$. Suppose two trees evaluate the same contraction of the same reconstructed leaf tensors in different orders. Interchanging finite sums identifies their reconstructed root values. The distance between their prescribed root values is then bounded by the sum of the two bounds in~\eqref{eq:assembly_weighted_error}.

\subsection{Correction of linear refinement equations}
\label{subsec:linear_correction}

Fix a finite comparison diagram. At each vertex $v$ let $E_v$ be a finite-dimensional Hilbert space
of amplitude functionals or retained linear data, and for an oriented edge
$e:u\to v$ let $T_e:E_u\to E_v$ be a fixed linear comparison map.
Refinement embeddings $\iota:H_v\to H_u$ give
$T_e(A)=A\iota$ on amplitude duals. For positive edge weights $w_e$, define
\begin{equation}
 \mathscr D:\bigoplus_vE_v\longrightarrow\bigoplus_{e:u\to v}E_v,
 \qquad
 (\mathscr Da)_e=\sqrt{w_e}(a_v-T_ea_u).
 \label{eq:linear_comparison_operator}
\end{equation}
The kernel consists of families satisfying $a_v=T_ea_u$ on every edge. For restrictions of amplitude functionals these are the compatible cocones. One may append linear constraints, such as the value on a reference state, to obtain an affine system $\mathscr Da=b$.

\begin{theorem}[Exact linear correction]
\label{thm:linear_repair}
Suppose $b\in\operatorname{ran}\mathscr D$ and $\mathscr D\neq0$. Let
$\mathscr D^\dagger$ denote its Moore--Penrose inverse and
$\sigma_+(\mathscr D)$ the smallest positive singular value of $\mathscr D$. Then
\begin{equation}
 a_{\mathrm{corr}}
   =a-\mathscr D^\dagger(\mathscr Da-b)
 \label{eq:linear_correction}
\end{equation}
is the unique nearest solution of $\mathscr Dx=b$ in the direct-sum Hilbert
norm, and
\begin{equation}
 \operatorname{dist}(a,\{x:\mathscr Dx=b\})
 =\|\mathscr D^\dagger(\mathscr Da-b)\|
 \leq\frac{\|\mathscr Da-b\|}{\sigma_+(\mathscr D)}.
 \label{eq:linear_repair_bound}
\end{equation}
The constant $1/\sigma_+(\mathscr D)$ is sharp.
\end{theorem}

\begin{proof}
Since $\mathscr Da-b\in\operatorname{ran}\mathscr D$,
$\mathscr D\mathscr D^\dagger(\mathscr Da-b)=\mathscr Da-b$.
Thus $\mathscr Da_{\mathrm{corr}}=b$. Moreover,
$a-a_{\mathrm{corr}}\in\operatorname{ran}\mathscr D^*
=(\ker\mathscr D)^\perp$. This is the orthogonality characterization of
the nearest point in the affine solution space. The singular-value
decomposition gives
$\|\mathscr D^\dagger\|=1/\sigma_+(\mathscr D)$. Equality is attained by taking $a=a_0+v$ for any solution $a_0$ and a unit right singular vector $v$ for $\sigma_+(\mathscr D)$.
\end{proof}

This correction enforces any normalization included among the rows of
$\mathscr D$. Positivity and bilinear gluing must be checked separately.
For edge equations $\mathscr D^*\mathscr D$ is a graph sheaf Laplacian
\cite{HansenGhrist2019}, with the two restrictions for $e:u\to v$
given by $\sqrt{w_e}T_e$ and $\sqrt{w_e}I_{E_v}$. When the edge maps arise from a consistent choice of unitary identifications, the ordinary graph Laplacian suffices.

\begin{proposition}[Comparison graphs and their spectral gaps]
\label{prop:comparison_graph_gap}
Consider only the edge equations~\eqref{eq:linear_comparison_operator}, with $b=0$. Suppose the underlying undirected graph $G$ is connected, has at least two vertices and admits unitary identifications $J_v:E\to E_v$ with $E\ne0$ such that $T_e=J_vJ_u^*$ for every $e:u\to v$.
Define the weighted graph Laplacian by
$\langle f,L_G f\rangle=\sum_{e:u\to v}w_e|f(v)-f(u)|^2$, counting
each comparison once. Let
$\lambda_2(L_G)>0$ be its first positive eigenvalue. For
$z_v=J_v^*a_v$ and $\bar z=|V(G)|^{-1}\sum_vz_v$, the corrected cocone is
$a_{\mathrm{corr},v}=J_v\bar z$, and
\begin{equation}
 \sum_v\|z_v-\bar z\|^2
 \leq\frac1{\lambda_2(L_G)}
        \sum_{e:u\to v}w_e\|z_v-z_u\|^2.
 \label{eq:comparison_graph_poincare}
\end{equation}
If $\mathcal S$ is a spanning tree with distance $d_{\mathcal S}$ measured in edges and
$\|z_v-z_u\|\leq\varepsilon$ on its edges, then for any two vertices $u,v$,
\begin{equation}
 \|z_v-z_u\|\leq d_{\mathcal S}(u,v)\varepsilon,
 \qquad
 \max_v\|z_v-\bar z\|\leq
       \operatorname{diam}(\mathcal S)\varepsilon.
 \label{eq:spanning_tree_residual_bound}
\end{equation}
\end{proposition}

\begin{proof}
Applying $J_v^*$ at vertex $v$ and to each edge ending at $v$ transforms $\mathscr D$ into the weighted incidence operator tensored with $I_E$. Thus $\mathscr D^*\mathscr D$ is unitarily equivalent to $L_G\otimes I_E$. The positive eigenvalues of $L_G$, each repeated $\dim E$ times, are the nonzero squared singular values of $\mathscr D$. The transformed kernel consists of constant families, so orthogonal projection is averaging. Expanding
each coordinate of $z-\bar z$ in a Laplacian eigenbasis gives
\eqref{eq:comparison_graph_poincare}. Along the unique tree path from $u$
to $v$, the difference $z_v-z_u$ is the signed sum of the edge differences.
The first inequality in~\eqref{eq:spanning_tree_residual_bound} follows.
Averaging it over $u$ gives the second.
\end{proof}

For the unweighted path on $N$ vertices the vectors with entries
$\cos(\pi j(v-1/2)/N)$, $1\le v\le N$, have eigenvalues
$2(1-\cos(\pi j/N))$ for $0\le j<N$, as substitution in the endpoint and interior equations shows. The eigenvalues are distinct, so these vectors form a basis. For the complete graph $L_G=NI-\mathbf1\mathbf1^*$. Hence the gaps are $2(1-\cos(\pi/N))$ and $N$, respectively. More generally, appending comparison rows while keeping the kernel fixed increases the quadratic form on its orthogonal complement and cannot decrease the smallest positive singular value.

\subsection{Truncating comparison maps and transporting Ward identities}
\label{subsec:truncation_ward_estimates}

Let $F$ be a functor from a finite comparison category to finite-dimensional Hilbert spaces and linear maps. Choose
$P_D:F(D)\to V_D$ and $s_D:V_D\to F(D)$ with $P_Ds_D=I$, and put
$\widehat F(f)=P_{D'}F(f)s_D$ for $f:D\to D'$.
For composable $f:D\to D'$ and $g:D'\to D''$, direct multiplication gives
\begin{equation}
 \widehat F(g)\widehat F(f)-\widehat F(gf)
 =P_{D''}F(g)(s_{D'}P_{D'}-I)F(f)s_D.
 \label{eq:truncated_functoriality_error}
\end{equation}
Since $P_Ds_D=I$, identities are preserved. Thus the retained maps define a functor exactly when the right side vanishes for all composable pairs. For orthogonal compression of $T^n$ followed by $T^m$, the right side is $-R_{m,n}$ in~\eqref{eq:general_compression_identity}.

There is also a direct perturbation estimate for amplitudes. Given
$A_D:F(D)\to\mathbb C$, define $A_D^{\mathrm{tr}}=A_Ds_D$ and write
\[
 r_f=A_{D'}F(f)-A_D,
 \qquad
 E_f=s_{D'}\widehat F(f)-F(f)s_D.
\]
Then
\begin{equation}
 \begin{aligned}
 A_{D'}^{\mathrm{tr}}\widehat F(f)-A_D^{\mathrm{tr}}
  &= A_{D'}E_f+r_fs_D,\\
 \|A_{D'}^{\mathrm{tr}}\widehat F(f)-A_D^{\mathrm{tr}}\|
  &\leq\|A_{D'}\|\|E_f\|+\|r_f\|\|s_D\|.
 \end{aligned}
 \label{eq:truncated_amplitude_error}
\end{equation}
The first term measures the failure of $s$ to intertwine the two comparisons. The second is the original refinement residual restricted to the retained space. If $G_D\subseteq F(D)$ is the span of symmetry variations, the Ward identities are $A_D|_{G_D}=0$. For a retained variation space $G_D^{\mathrm{tr}}\subseteq V_D$, the inclusion $s_D(G_D^{\mathrm{tr}})\subseteq G_D$ therefore preserves these identities.

For a specified linear symmetry variation $X$, a Ward identity takes the form $AX=0$. A discrete symmetry $g$ gives $X=g-I$. The following estimate compares local and assembled Ward identities.

\begin{proposition}[Ward identities under assembly]
\label{prop:ward_transfer}
Let $m:E_{\mathrm{loc}}\to E$ be a surjective linear assembly map between finite-dimensional Hilbert spaces and let
$r:E\to E_{\mathrm{loc}}$ be a linear right inverse. Let
$A:E\to\mathbb C$ and $\sigma:E_{\mathrm{loc}}\to\mathbb C$ be linear functionals, and let
$X:E\to E$, $X_{\mathrm{loc}}:E_{\mathrm{loc}}\to E_{\mathrm{loc}}$ be linear maps.
With
\[
 E_A=Am-\sigma,\qquad E_X=Xm-mX_{\mathrm{loc}},
\]
one has
\begin{equation}
 \|AX\|
 \leq\|r\|\bigl(
    \|\sigma X_{\mathrm{loc}}\|
   +\|E_A\|\|X_{\mathrm{loc}}\|
   +\|A\|\|E_X\|\bigr).
 \label{eq:ward_transfer_bound}
\end{equation}
In particular, exact assembly, exact compatibility of the symmetry
generators, and local Ward identities imply the global Ward identity.
\end{proposition}

\begin{proof}
Since $mr=I$, the identities defining $E_A,E_X$ give
\[
 AX=AXmr
   =\bigl((\sigma+E_A)X_{\mathrm{loc}}+AE_X\bigr)r.
\]
Taking norms proves the claim.
\end{proof}

For $E\neq\{0\}$, a right inverse of minimum operator norm is $r=m^\dagger$, with
$\|r\|=1/\sigma_+(m)$. Indeed, $rx-m^\dagger x$ lies in $\ker m$, orthogonal to $m^\dagger x$, for any right inverse $r$. A uniform lower bound on $\sigma_+(m)$ therefore controls the cost of lifting variations through the assembly map.

\subsection{Local stability of an iterative map}
\label{subsec:local_update_stability}

An iteration can converge to a fixed point with a nonzero gluing defect, as in Section~\ref{subsec:finite_group_fixed_retained_operator}. When the residual vanishes at the fixed point, the derivative of the update gives a local decay estimate.

\begin{proposition}[Decay near a compatible fixed point]
\label{prop:local_residual_decay}
Let $U$ be an open set in a finite-dimensional normed space and let
$R:U\to U$ be differentiable at $x_*$, with $R(x_*)=x_*$. Suppose
the spectral radius of $DR(x_*)$ is less than one. Let
$\Phi:U\to W$ be a locally Lipschitz map into a normed space $W$ with $\Phi(x_*)=0$.
For every $q$ strictly between that spectral radius and one, there are an
equivalent norm, a neighborhood $U_q$ of $x_*$, and a constant $C_q$ such that
\begin{equation}
 \|\Phi(R^nx)\|
 \leq C_q q^n\|x-x_*\|\qquad(x\in U_q,\ n\geq0).
 \label{eq:local_residual_decay}
\end{equation}
The same conclusion holds on a quotient by redundant directions when both
$R$ and $\Phi$ descend to that quotient and satisfy the stated hypotheses
there.
\end{proposition}

\begin{proof}
Put $A=DR(x_*)$ and choose $\rho$ strictly between its spectral radius and $q$. In the equivalent norm
\[
 \|x\|_*=\sum_{j\ge0}\rho^{-j}\|A^jx\|
\]
one has $\|Ax\|_*\le\rho\|x\|_*$. The series converges by the spectral radius formula, and its first term is $\|x\|$. Using this norm throughout, differentiability at $x_*$ gives a ball centered at $x_*$ on which
\[
 \|R(x)-x_*\|
 \leq\rho\|x-x_*\|+(q-\rho)\|x-x_*\|
 =q\|x-x_*\|.
\]
This ball is forward invariant. Iteration and the local Lipschitz bound
$\|\Phi(x)\|\leq C_q\|x-x_*\|$ give
\eqref{eq:local_residual_decay}. Applying the same argument in the quotient
proves the last assertion.
\end{proof}

For a fixed finite set of matrices, refinement residuals are linear and
tensor gluing residuals are polynomial, so the required local Lipschitz
property follows directly. For a growing family of diagrams, a common contraction factor, a common Lipschitz bound and uniformly equivalent adapted norms give a uniform estimate on the corresponding invariant neighborhoods.

\section{Compatible extensions and retained spaces}
\label{sec:kan}

There are two ways to prescribe what a retained space must represent. One can specify vectors to discard and close their spans under the comparison maps. Alternatively, one can specify measurements to preserve and ask which vectors remain invisible after every subsequent operation. We first extend the microscopic data to a common comparison category, then solve both quotient problems.

\subsection{Extension of a compatible cocone}
\label{subsec:compatible-kan-extension}

Let $i:\mathcal C\hookrightarrow\mathcal E$ be a full inclusion of small comparison categories and let $F:\mathcal C\to\mathbf{Vect}_{\mathbb C}$ be a functor. The pointwise left Kan extension is
\begin{equation}
 (\operatorname{Lan}_iF)(D)
   =\operatorname*{colim}_{(C,\alpha)\in(i\downarrow D)}F(C),
 \label{eq:correct-pointwise-kan}
\end{equation}
where an object of $(i\downarrow D)$ is an arrow $\alpha:i(C)\to D$ and a morphism $(C,\alpha)\to(C',\alpha')$ is an arrow $h:C\to C'$ with $\alpha'i(h)=\alpha$. Postcomposition by $f:D\to D'$ defines the comparison map of the extension.

Explicitly, take one copy of $F(C)$ for every $(C,\alpha)$, with inclusion $\iota_{C,\alpha}$ into their direct sum. Divide by the span of
\[
 \iota_{C,\alpha}x-\iota_{C',\alpha'}F(h)x
 \qquad(\alpha'i(h)=\alpha,\ x\in F(C)).
\]
The map for $f$ sends the class of $\iota_{C,\alpha}x$ to that of $\iota_{C,f\alpha}x$. We write $\underline{\mathbb C}$ for the constant functor with value $\mathbb C$.
\begin{lemma}
\label{lem:unconditional-cocone-extension}
Every natural transformation $a:F\Rightarrow\underline{\mathbb C}$ induces a unique natural transformation
\[
 a^{\operatorname{Lan}}:\operatorname{Lan}_iF
        \Longrightarrow\underline{\mathbb C}
\]
whose composite with each canonical colimit map $F(C)\to(\operatorname{Lan}_iF)(D)$ is $a_C$.
\end{lemma}

\begin{proof}
For fixed $D$, the maps $a_C$ form a cocone with vertex $\mathbb C$ on the diagram in~\eqref{eq:correct-pointwise-kan}. The universal property of its colimit gives the required functional. If $f:D\to D'$, its two possible composites with every canonical map from $F(C)$ agree with $a_C$, so uniqueness gives naturality. This argument also applies to an empty indexing category, whose colimit is the zero vector space.
\end{proof}

For a disconnected indexing category, the colimit separates into a direct sum over connected components, and the induced amplitude is the sum of the component amplitudes. For an empty indexing category it is the zero functional.

\begin{definition}[Final subcategory]
\label{def:final-testing-subcategory}
An inclusion $j_D:\mathcal J_D\hookrightarrow(i\downarrow D)$ is final if, for every object $\beta$ of $(i\downarrow D)$, the comma category $(\beta\downarrow j_D)$ is nonempty and connected. Its objects are arrows $\beta\to j_D(J)$ in $(i\downarrow D)$.
\end{definition}

Finality gives a canonical isomorphism \cite[Lemma~4.17.2]{StacksProjectCofinal}
\begin{equation}
 \operatorname*{colim}_{(C,\alpha)\in\mathcal J_D}F(C)
       \cong (\operatorname{Lan}_iF)(D).
 \label{eq:final-testing-colimit}
\end{equation}
Indeed, a cocone on the smaller diagram extends to an object $\beta$ by choosing an arrow $\beta\to j_D(J)$. Connectedness of $(\beta\downarrow j_D)$ makes the composite independent of the choice. For an arrow $\beta\to\beta^\prime$, precompose a choice at $\beta^\prime$ with this arrow to obtain the cocone identity at $\beta$. The construction gives mutually inverse correspondences between cocones, which proves~\eqref{eq:final-testing-colimit} by their universal properties.

\subsection{Functorial finite diagrams and quotients}
\label{subsec:functorial-finite-diagrams}

To obtain finite-dimensional objects, choose finite full subcategories $\mathcal J_D\subseteq(i\downarrow D)$ such that postcomposition by every arrow $f:D\to D'$ sends $\mathcal J_D$ into $\mathcal J_{D'}$. Define
\begin{equation}
 T(D)=\operatorname*{colim}_{(C,\alpha)\in\mathcal J_D}F(C).
 \label{eq:finite-testing-extension}
\end{equation}
Assume throughout this subsection that all $F(C)$ are finite dimensional. Then so is each $T(D)$. Universal properties induce maps $T(f):T(D)\to T(D')$, and uniqueness gives
\[
 T(gf)=T(g)T(f),\qquad T(\mathrm{id}_D)=\mathrm{id}_{T(D)}.
\]
The inclusions of the indexing categories induce a natural map
$\eta:T\Rightarrow\operatorname{Lan}_i F$. Hence
$a^T=a^{\operatorname{Lan}}\eta$ is a natural amplitude on $T$.
Finality of each inclusion makes $\eta$ an isomorphism by~\eqref{eq:final-testing-colimit}.

Closure under postcomposition alone gives no such guarantee. For instance, choosing every $\mathcal J_D$ empty gives $T=0$ even when $F$ is nonzero. At the opposite extreme, including $(C,\mathrm{id}_{i(C)})$ for every $C$ forces all objects $(C,\alpha)$ to occur, by postcomposition with $\alpha$. Fullness then gives the whole comma category. When $\mathcal E$ is finite, one can form closed families by starting with a collection of arrows out of microscopic objects and adjoining all their postcomposites.

\begin{proposition}[Natural retained quotients]
\label{prop:natural-retained-quotients}
Let $T:\mathcal E\to\mathbf{FinVect}_{\mathbb C}$ be the functor just constructed. Suppose subspaces $N_D\subseteq T(D)$ satisfy
\begin{equation}
 T(f)N_D\subseteq N_{D'}
       \quad\text{for every }f:D\to D'.
 \label{eq:stable-retained-kernels}
\end{equation}
Then $E(D)=T(D)/N_D$ is a functor and the quotient maps $P_D:T(D)\to E(D)$ form a natural transformation. The amplitude $a^T$ descends to a natural amplitude $a^E$ on $E$ if and only if
\begin{equation}
 a_D^T(N_D)=0\quad\text{for every }D.
 \label{eq:amplitude-kernel-annihilation}
\end{equation}
\end{proposition}

\begin{proof}
Condition~\eqref{eq:stable-retained-kernels} makes
\[
 E(f)[v]=[T(f)v]
\]
well defined. It also gives the functor laws and $E(f)P_D=P_{D'}T(f)$. Condition~\eqref{eq:amplitude-kernel-annihilation} is exactly the criterion for a functional to factor through $P_D$. The resulting functionals are natural because their two composites with the surjection $P_D$ agree by naturality of $a^T$.
\end{proof}

\begin{proposition}[Stable closure of discarded subspaces]
\label{prop:stable-kernel-closure}
Suppose $\mathcal E$ is finite. Given subspaces $N_D^0\subseteq T(D)$, define
\begin{equation}
 N_D=\sum_{\substack{C\in\operatorname{Ob}\mathcal E\\f:C\to D}}
                  T(f)N_C^0.
 \label{eq:stable-kernel-closure}
\end{equation}
This is the smallest family containing $N_D^0$ and satisfying~\eqref{eq:stable-retained-kernels}. It is computable by taking the column span of the matrices $T(f)$ applied to bases of the $N_C^0$. For the natural amplitude $a^T$, condition~\eqref{eq:amplitude-kernel-annihilation} holds for this family if and only if $a_D^T(N_D^0)=0$ for all $D$.
\end{proposition}

\begin{proof}
The identity arrow shows $N_D^0\subseteq N_D$. For $g:D\to D'$, each summand satisfies $T(g)T(f)N_C^0=T(gf)N_C^0\subseteq N_{D'}$, proving stability. Every stable family containing the initial subspaces contains each summand in~\eqref{eq:stable-kernel-closure}, which proves minimality. Finally, naturality gives $a_D^TT(f)=a_C^T$. It therefore suffices that all initial subspaces are annihilated. Necessity follows from their inclusion in the closure.
\end{proof}

The closure can fill an entire space $T(D)$, giving the zero retained quotient at that object. A specified collection of linear observables $\mathcal O_D\subseteq T(D)^*$ is preserved exactly when
\[
 N_D\subseteq\bigcap_{\ell\in\mathcal O_D}\ker\ell.
\]
The retained dimension can be computed and the inclusion checked by finite-dimensional linear algebra.

A retained functional can also be specified using sections. Suppose maps $S_D:E(D)\to T(D)$ satisfy
\begin{equation}
 P_DS_D=\mathrm{id}_{E(D)},\qquad
 T(f)S_D=S_{D'}E(f).
 \label{eq:natural-retained-sections}
\end{equation}
Then $a_D^{\mathrm{ret}}=a_D^TS_D$ is natural. The second equation in~\eqref{eq:natural-retained-sections} ensures that the sections commute with comparison maps. If~\eqref{eq:amplitude-kernel-annihilation} holds, every section gives the same retained functional.

\subsection{Recovery from the microscopic restriction}
\label{subsec:kan-fixed-objects}

For a functor $G:\mathcal E\to\mathbf{Vect}_{\mathbb C}$, the canonical comparison is
\[
 \epsilon_G:\operatorname{Lan}_i(G|_{\mathcal C})\longrightarrow G.
\]
At $D$ the map sends the class of $\iota_{C,\alpha}x$ to $G(\alpha)x$. The relations in the direct sum vanish by functoriality of $G$.

\begin{proposition}
\label{prop:lan-fixed-objects}
For a full inclusion $i$, the canonical map $\epsilon_G$ is an isomorphism if and only if $G$ is isomorphic to $\operatorname{Lan}_iF$ for some $F:\mathcal C\to\mathbf{Vect}_{\mathbb C}$.
\end{proposition}

\begin{proof}
For each $C\in\mathcal C$, the object $(C,\mathrm{id}_{i(C)})$ is terminal
in $(i\downarrow i(C))$ by full faithfulness. Consequently, if
$G=\operatorname{Lan}_i F$, then $G(i(C))$ identifies naturally with $F(C)$.
Under these identifications the source and target of $\epsilon_G(D)$
are colimits of the same diagram, and $\epsilon_G(D)$ carries each
generator to its namesake. Hence it is an isomorphism. The same holds
after any natural isomorphism of $G$. The converse follows by taking
$F=G|_{\mathcal C}$.
\end{proof}

This criterion recovers the linear comparisons from the microscopic restriction. Bilinear gluing imposes a further condition on the subspaces to be discarded.
\subsection{Minimal quotients preserving observables and gluing}
\label{subsec:observable}

Let a finite directed graph have spaces $V_v$ of finite dimension and linear maps
$T_e:V_v\to V_w$ on edges $e:v\to w$. Let $\Lambda_v:V_v\to Z_v$ collect
the prescribed linear measurements. A family $N_v\subseteq V_v$ preserves
these measurements on the quotients if $N_v\subseteq\ker\Lambda_v$.
The comparison maps descend if $T_eN_v\subseteq N_w$. We also allow finitely
many bilinear operations $C:V_a\times V_b\to V_c$. For example, the vertices
can represent kernel spaces and the operations can be interface contractions.

\begin{lemma}\label{lem:bilinear-descent}
A bilinear map $C$ induces a bilinear operation on the three quotient spaces
if and only if
\begin{equation}
 C(N_a,V_b)\subseteq N_c,\qquad C(V_a,N_b)\subseteq N_c.
 \label{eq:bilin-descent}
\end{equation}
\end{lemma}
\begin{proof}
In the quotient a zero input gives zero output, proving necessity.
Changing representatives by $u\in N_a$ and $v\in N_b$ changes the output
by $C(u,y)+C(x,v)+C(u,v)$, which belongs to $N_c$ by~\eqref{eq:bilin-descent}.
Surjectivity of the quotient maps gives uniqueness.
\end{proof}

For each $C$ adjoin the linear maps $C(-,b_j)$ and $C(a_i,-)$ as edges,
where $(a_i)$ and $(b_j)$ are bases of the two input spaces. In this enlarged
graph let $T_p$ be the composite along a directed path $p$, including the
identity for a path of length zero. For a single endomorphism and no bilinear
operations the following construction gives the usual unobservable subspace
of a linear system \cite{Hespanha2018}. For a graph with only linear edges, extend each
edge map by zero on the other summands of $\bigoplus_v V_v$. A product
along a noncomposable word then vanishes. Intersecting the kernels of
all measured products recovers the path criterion below, as in switched
linear systems \cite[Eq.~(4.5)]{Petreczky2011}.

There is also an algebraic formulation. At vertex $v$ take the equivalence
relation $\Lambda_v x=\Lambda_v y$. The largest congruence contained
in these relations is obtained by requiring equivalence after every
composition of operations with all but one argument fixed
\cite{ClimentCosme2020}. Include the vector space operations so that
the congruence classes of zero are subspaces. On differences of two
inputs the vector space operations contribute only scalar multiples
of the identity. Bilinearity allows one to use just the basis elements
as fixed arguments. This gives a finite computation even for a graph
with cycles.

\begin{theorem}[Minimal retained spaces]\label{thm:observable}
There is a largest family of discarded subspaces preserving all measurements
and admitting all comparisons and bilinear operations on the quotients. It is
independent of the chosen bases and is given by
\begin{equation}
 N_v^{\max}=\bigcap_{w}\bigcap_{p:v\to w}\ker(\Lambda_wT_p).
 \label{eq:observable}
\end{equation}
Each other family of such quotients maps onto $(V_v/N_v^{\max})_v$ by unique
maps commuting with the original quotient maps. In particular these retained
dimensions are simultaneously minimal.

Put $d=\sum_v\dim\ker\Lambda_v$. Starting with $N_v^{(0)}=\ker\Lambda_v$,
form
\begin{equation}
 N_v^{(r+1)}=N_v^{(r)}\cap\bigcap_{e:v\to w}T_e^{-1}N_w^{(r)}.
 \label{eq:observable-iteration}
\end{equation}
Then $N_v^{(d)}=N_v^{\max}$, even in the presence of cycles. The bound $d$
on the number of strict updates is optimal.
\end{theorem}
\begin{proof}
By bilinearity, stability under the added edges is equivalent
to~\eqref{eq:bilin-descent}, independently of the bases. The empty paths
in~\eqref{eq:observable} impose $N_v^{\max}\subseteq\ker\Lambda_v$.
If $x\in N_v^{\max}$ and $e:v\to w$, each continuation $p:w\to u$ gives
$\Lambda_u T_pT_ex=0$. Thus $T_ex\in N_w^{\max}$.
Every admissible family is stable under each path, so it lies in every
kernel in~\eqref{eq:observable}. The claimed surjections follow by factoring
the quotient maps through any such family. They intertwine the induced
operations since they agree on all representatives.

Induction on $r$ shows that $N_v^{(r)}$ imposes precisely the paths of
length at most $r$. Each strict update decreases $\sum_v\dim N_v^{(r)}$
by at least one. An unchanged family is fixed, so the iteration stabilizes
by step $d$. For sharpness take one vertex with basis $e_0,\ldots,e_d$,
let $\Lambda$ extract coordinate zero, and take the loop
$Te_0=0$, $Te_j=e_{j-1}$ for $j\ge1$. At step $r\le d$ the remaining
space is spanned by $e_{r+1},\ldots,e_d$.
\end{proof}

A prescribed family $N_v^0$ is contained in an admissible discarded family exactly when $N_v^0\subseteq
N_v^{\max}$ at every vertex. This is the dual question to the closure in
Proposition~\ref{prop:stable-kernel-closure}. One may compute the iteration
by row reduction, adjoining to the current rows at $v$ the rows at $w$
multiplied on the right by $T_e$ for each outgoing $e:v\to w$.

Two consequences clarify the role of the interface. If the scalar output of the
pairing $\sum_u\nu_U(u)f(u)g(u)$ is preserved, then $N_c=0$. Testing against
coordinate functions in~\eqref{eq:bilin-descent} forces both input kernels to
vanish. Thus a nondegenerate pairing on the full interface spaces determines
all interface states. For a restricted set of measurements the answer can be
different. In the two-mode model~\eqref{eq:finite_group_retained_discarded_mixing}
take one loop $T_w$ and $\Lambda=s^*$. The initial kernel is
$\operatorname{span}\{v,\chi_{12}\}$. Since $s^*T_wv=\ell e_1$ and
$T_w\chi_{12}=0$, the minimal quotient has dimension three if $\ell\ne0$ and
two if $\ell=0$. The additional dimension is exactly the mode responsible
for $\Delta$.

\begin{corollary}\label{cor:observability-stability}
Equip the spaces with Hilbert norms. Stack the measurements in
$\mathcal O_vx=(\Lambda_wT_px)_{w,\ p:v\to w,\ |p|\le d}$ over all endpoints $w$ and paths, with the direct-sum norm.
Then $\dim(V_v/N_v^{\max})=\operatorname{rank}\mathcal O_v$. For
$\mathcal O_v\ne0$ and $x,y\in V_v$,
\[
 \operatorname{dist}(x-y,N_v^{\max})
 \le \frac{\|\mathcal O_vx-\mathcal O_vy\|}{\sigma_+(\mathcal O_v)} .
\]
The factor is optimal for the specified measurements and norms.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:observable} identifies $\ker\mathcal O_v$ with $N_v^{\max}$.
On $(N_v^{\max})^\perp$ the measurement map has least singular
value $\sigma_+(\mathcal O_v)$. Apply its lower bound to the projection
of $x-y$ onto this complement. A corresponding unit right singular
vector gives equality.
\end{proof}

The quotient is independent of the bases used for partial contractions.
The least positive singular value may depend on their normalization. For the preceding loop
with $\ell\ne0$, the measurement $s^*T_wv=\ell e_1$ already shows why
recovery becomes ill-conditioned as the mixing tends to zero. Indeed,
$\mathcal O v=(0,\ell e_1,2m\ell e_1)$ for $d=2$, so
$\sigma_+(\mathcal O)\le|\ell|\sqrt{1+4|m|^2}$.

\subsection{Gluing defects and minimal realizations}
\label{subsec:hankel}

For a single self-adjoint transfer the rank of a Hankel matrix gives
the minimum dimension of a linear realization. The rank argument goes
back to Ho and Kalman \cite{HoKalman1966}. For a finite list of powers
this is a special case of partial realization theory
\cite{PetreczkySchuppen2011}. Self-adjointness gives a Gram factorization
and allows one to attain the minimum by orthogonal compression, as in
the moment exactness of block Gauss quadrature \cite{Fenu2013}.
The Gram matrix of the discarded components counts the extra states. A second Gram matrix determines the optimal errors at intermediate dimensions.

Let $T=T^*$ be a contraction, $s:V\to\mathcal H$ an isometry and $S_j=s^*T^js$ as in Section~\ref{sec:compression}.
For $r\ge1$ form the block Hankel matrix $H_r$ and the matrix of defects $G_r$,
\begin{equation}
 H_r=(S_{i+j})_{i,j=0}^r,\qquad
 G_r=(S_{i+j}-S_iS_j)_{i,j=1}^r,\qquad H_0=I_V .
 \label{eq:defect-hankel}
\end{equation}
A realization on $M$ through length $\ell$ consists of linear maps
$J:V\to M$, $A:M\to M$ and $L:M\to V$ with $S_j=LA^jJ$ for $0\le j\le\ell$.

\begin{theorem}[Dimension determined by gluing defects]\label{thm:hankel}
For each $\ell\in\{2r,2r+1\}$ the minimum state dimension of a realization through length $\ell$ is
\begin{equation}
 \operatorname{rank}H_r=\dim V+\operatorname{rank}G_r .
 \label{eq:rank-formula}
\end{equation}
It is attained with $A$ a self-adjoint contraction, $J$ an isometry and
$L=J^*$. There exists a single realization of this dimension for all powers of the given transfer if and only if $\operatorname{rank}H_{r+1}=\operatorname{rank}H_r$.

For any approximation $\widetilde S_j=LA^jJ$ on an $m$-dimensional space
with $m<\operatorname{rank}H_r$,
\begin{equation}
 \max_{0\le j\le 2r}\|S_j-\widetilde S_j\|_{\mathrm{op}}
 \ge \frac{\lambda_{m+1}(H_r)}{r+1},
 \label{eq:hankel-lower}
\end{equation}
where the eigenvalues are listed in decreasing order.
\end{theorem}

\begin{proof}
Define $X_r:V^{r+1}\to\mathcal H$ by $X_r x=\sum_{j=0}^r T^jsx_j$ and put
$\mathcal K_r=\operatorname{im}X_r$. Self-adjointness gives $H_r=X_r^*X_r$.
In particular the rectangular Hankel matrix $X_r^*X_{r+1}$
has the same rank as $H_r$, since it contains $H_r$ and its rank is
at most $\operatorname{rank}X_r$. By taking adjoints, the same holds for
$X_{r+1}^*X_r$. These are the rectangular rank conditions of partial
realization theory \cite[Appendix~B of the preprint]{PetreczkySchuppen2011}.
The space $\mathcal K_r$ is the orthogonal sum of $sV$ and the span of
$QT^j sV$ for $1\le j\le r$. By~\eqref{eq:compression_return_identity},
$G_r$ is the Gram matrix of the latter block columns. This proves~\eqref{eq:rank-formula}
and in particular $G_r\ge0$.

Any realization through length $2r$ factors $H_r$ as the block column
$(LA^i)_{i=0}^r$ times the block row $(A^jJ)_{j=0}^r$. Hence its state
dimension is at least $\operatorname{rank}H_r$. To attain this bound, take
$M=\mathcal K_r$, let $J$ be $s$ with codomain $M$, and put
$A=P_M T|_M$ for the orthogonal projection $P_M$. By induction,
$A^jJ=T^js$ for $0\le j\le r$. For $0\le i,j\le r$ this gives
\[
 J^*A^{i+j}J=(T^is)^*T^js,\qquad
 J^*A^{i+j+1}J=(T^is)^*P_MT^{j+1}s=S_{i+j+1}.
\]
The first identity gives $S_{i+j}$. The second uses $T^isV\subseteq M$.
If $H_{r+1}$ and $H_r$ have the same rank then $\mathcal K_{r+1}=\mathcal K_r$,
so $T\mathcal K_r\subseteq\mathcal K_r$ and the realization gives every power.
Conversely, a realization of dimension $\operatorname{rank}H_r$ at every length
factors $H_{r+1}$ through this same space, forcing equality of the ranks.

Finally, $\widetilde H_r=(\widetilde S_{i+j})_{i,j=0}^r$ has rank at most
$m$. Its kernel contains a unit vector in the span of the first $m+1$
eigenvectors of $H_r$. Therefore
$\lambda_{m+1}(H_r)\le\|H_r-\widetilde H_r\|_{\mathrm{op}}$.
A block matrix with $r+1$ block rows and columns has norm at most $r+1$
times the largest block norm, by Cauchy--Schwarz. This proves~\eqref{eq:hankel-lower}.
\end{proof}

The rank test for all lengths uses the actual next moment $S_{2r+2}$.
The existence of a rank-preserving extension of truncated moments
\cite{KimseyTrachana2022} is a different question. For instance, take
multiplication by $x$ on $L^2$ of either of the probability measures
\[
 \mu=\tfrac12(\delta_{-1/2}+\delta_{1/2}),\qquad
 \nu=\tfrac18(\delta_{-1}+\delta_1)+\tfrac34\delta_0
\]
and retain the constants. Both give $(S_0,S_1,S_2,S_3)=(1,0,1/4,0)$. Both have $\operatorname{rank}H_1=2$.
The fourth moments are $1/16$ and $1/4$, respectively.
The ranks of $H_2$ are two and three, since $1,x,x^2$ span the
functions on either support by interpolation.

Now prescribe all powers up to $2r-1$ and allow an error at step $2r$.
For $r\ge1$ put
\begin{equation}
 H=H_{r-1},\qquad C=\begin{pmatrix}S_r\\ \vdots\\ S_{2r-1}\end{pmatrix},
 \qquad \Gamma_r=S_{2r}-C^*H^\dagger C ,
 \label{eq:gamma}
\end{equation}
where the dagger denotes the Moore--Penrose inverse.
This generalized Schur complement \cite{Carlson1974} measures the
excess over the lower endpoint for the next matrix moment on $[-1,1]$
\cite[Theorem~11.2]{Fritzsche2017}. Indeed, if $E_T$ is the spectral measure of $T$, then
$S_j=\int_{-1}^1 x^j\,d(s^*E_Ts)(x)$. Approximation with some
blocks fixed is a classical matrix problem \cite{DeMoorGolub1991}.
Here the optimal matrix approximants must also be realizable by powers
of a single operator.

\begin{proposition}[Optimal error at the next even step]\label{cor:optimal-memory}
The matrix $\Gamma_r$ is positive semidefinite. Put $d=\dim V$,
fix an integer $0\le h\le\operatorname{rank}\Gamma_r$ and list the eigenvalues of $\Gamma_r$ as
$\lambda_1\ge\cdots\ge\lambda_d\ge0$. Among all linear realizations
of dimension $\operatorname{rank}H+h$ satisfying $LA^jJ=S_j$ for
$0\le j<2r$,
\begin{equation}
 \min\|S_{2r}-LA^{2r}J\|_p
 =\|(\lambda_{h+1},\ldots,\lambda_d)\|_{\ell^p},
 \qquad 1\le p\le\infty ,
 \label{eq:optimal-tail}
\end{equation}
with an empty tail of norm zero. A nested family of subspaces of
$\mathcal H$ attains these minima by orthogonal compression of $T$,
simultaneously for all $p$.
\end{proposition}
\begin{proof}
Set $X=X_{r-1}$, $\mathcal K=\mathcal K_{r-1}$ and $Y=T^rs$.
Then $H=X^*X$, $C=X^*Y$, $HH^\dagger C=C$ and
$XH^\dagger X^*=P_{\mathcal K}$. The last two identities follow
from a singular value decomposition of $X$, including when $H$ is
singular. It follows that
\[
 Z=(I-P_{\mathcal K})Y,\qquad \Gamma_r=Z^*Z,\qquad
 \mathcal K_r=\mathcal K\oplus\operatorname{im} Z .
\]

For any competing realization the Hankel matrix $\widetilde H_r$
factors through its state space. The prescribed powers fix every block
except the last diagonal block, even if $A$ is not self-adjoint.
For the invertible matrix $U$ below, block elimination gives
\[
 U=\begin{pmatrix}I&-H^\dagger C\\0&I\end{pmatrix},\qquad
 U^*\begin{pmatrix}H&C\\C^*&LA^{2r}J\end{pmatrix}U
   =\begin{pmatrix}H&0\\0&L A^{2r}J-C^*H^\dagger C\end{pmatrix}.
\]
Hence $W=LA^{2r}J-C^*H^\dagger C$ has rank at most $h$.
The error is $\Gamma_r-W$. By the low-rank approximation theorem
\cite{EckartYoung1936,Mirsky1960} its norm is bounded below by the
right side of~\eqref{eq:optimal-tail}. Indeed, for $1\le j\le d-h$
the span of the first $j+h$ eigenvectors of $\Gamma_r$ intersects
$\ker W$ in dimension at least $j$. On this intersection
$\|(\Gamma_r-W)x\|\ge\lambda_{j+h}\|x\|$. The min--max principle
gives $s_j(\Gamma_r-W)\ge\lambda_{j+h}$.

Choose an ordered orthonormal system of left singular vectors of $Z$
for its positive singular values in decreasing order. Let $R_h$
project onto the first $h$ vectors. Take
\[
 M_h=\mathcal K\oplus\operatorname{im}R_h,\quad
 A=P_{M_h}T|_{M_h},\quad J=s:V\to M_h,\quad L=J^* .
\]
Induction gives $A^jJ=T^js$ for $j<r$ and $A^rJ=P_{M_h}Y$.
Write $j<2r$ as $a+b$ with $0\le a<r$, $0\le b\le r$.
Since $T^asV\subseteq M_h$, the operator product
$(A^aJ)^*A^bJ$ equals $S_j$. At the next step the error is
\[
 S_{2r}-J^*A^{2r}J=Y^*(I-P_{M_h})Y=Z^*(I-R_h)Z .
\]
Its eigenvalues are the indicated tail together with $h$ zeros.
The family starts at $\mathcal K_{r-1}$ and ends at $\mathcal K_r$.
\end{proof}

For dimensions above $\operatorname{rank}H_r$, append unused states to an exact realization. For $r=1$ we have $H=I_V$, $Z=B$, $\Gamma_1=\Delta$ and
$\dim M_h=d+h$. Thus with $LJ=I_V$ and $LAJ=S_1$ fixed, the least
two-step error is the norm of the eigenvalue tail of $\Delta$.
The optimization is over linear systems. The minimizing subspaces
need not arise from partitions of a configuration space.

For the two-mode compression in~\eqref{eq:finite_group_retention_isometry} the additional dimension is one when $\alpha\ne\beta$. The resulting
three-dimensional space is invariant and realizes every power. More generally,
for a single self-adjoint loop with measurement $\Lambda=s^*$,
\[
 N^{\max}=\bigcap_{j\ge0}\ker(s^*T^j)
         =\Bigl(\sum_{j\ge0}T^jsV\Bigr)^\perp .
\]
Thus the eventual Krylov space realizes the minimal quotient of
Theorem~\ref{thm:observable}. In the $k$-channel example of
Proposition~\ref{prop:finite_group_parallel_channels},
$\operatorname{rank}\Delta^{(k)}=2^k-1$. Reproducing $S_0,S_1,S_2,S_3$
therefore needs $2^{k+1}-1$ states even though the operator norm of the
defect is independent of $k$. Each nonvacuum retained tensor basis vector, embedded by $s^{\otimes k}$, has spectral support on eigenvalues $\pm a^j$, where $j$ counts its excited
factors. Its second iterate is $a^{2j}$ times itself. Consequently
$\mathcal K_1$ is invariant under $T^{(k)}$ and the same dimension suffices for all powers.
The largest defect eigenvalue $a^2$ has multiplicity $k$.
By~\eqref{eq:optimal-tail}, even a strict improvement on the two-step
operator error $a^2$ at fixed $S_0,S_1$ requires at least $k$ additional states.

\subsection{Normalized least-squares fitting}
\label{subsec:unique-linear-fit}

Fix a finite-dimensional space $V$ of amplitude or kernel coefficients. For positive integers $p,m$, let $S:\mathbb C^p\to V$ be an injective linear map for a retained linear ansatz and let $L:V\to\mathbb C^m$ be the linear map collecting the selected measurements. Put $J=LS$ and fix a positive-definite Hermitian matrix $W$ on $\mathbb C^m$. For target data $y\in\mathbb C^m$, consider the problem
\begin{equation}
\underset{\theta\in\mathbb C^p}{\operatorname{minimize}}\quad
     (J\theta-y)^*W(J\theta-y).
 \label{eq:linear-ansatz-fit}
\end{equation}

\begin{proposition}
\label{prop:unique-smooth-linear-fit}
If $J$ is injective, then~\eqref{eq:linear-ansatz-fit} has the unique solution
\begin{equation}
 \theta(y)=(J^*WJ)^{-1}J^*Wy.
 \label{eq:linear-fit-formula}
\end{equation}
The solution depends linearly, and hence smoothly, on $y$. The map
\begin{equation}
 \Pi_{\mathrm{fit}}
       =S(J^*WJ)^{-1}J^*WL:V\longrightarrow V
 \label{eq:fit-projection}
\end{equation}
is a bounded projection onto $\operatorname{im}S$. Moreover,
\begin{equation}
 \|\theta(y)-\theta(y')\|_2
   \leq\frac{\|W^{1/2}(y-y')\|_2}
                {\sigma_{\min}(W^{1/2}J)}.
 \label{eq:fit-stability}
\end{equation}
\end{proposition}

\begin{proof}
For every nonzero $v$, one has $v^*J^*WJv=\|W^{1/2}Jv\|_2^2>0$, so the normal matrix is positive definite. Completing the square gives~\eqref{eq:linear-fit-formula} and uniqueness. Formula~\eqref{eq:fit-projection} acts as the identity on $S\mathbb C^p$, so it is a projection onto that subspace. The operator taking $W^{1/2}y$ to $\theta(y)$ is the left pseudoinverse of the full-column-rank matrix $W^{1/2}J$. Its norm is the reciprocal of the smallest singular value, proving~\eqref{eq:fit-stability}.
\end{proof}

\begin{corollary}[Affine normalized ansatz]
\label{cor:affine-normalized-fit}
Let $\mathcal N:V\to Z$ be a linear constraint map, and fix $c\in Z$. Choose $v_0\in V$ and an injective $S:\mathbb C^p\to V$ with $\mathcal Nv_0=c$ and $\mathcal NS=0$. If $J=LS$ is injective, the least-squares fit in the affine ansatz $v_0+S\mathbb C^p$ is unique and equals
\begin{equation}
 v_{\mathrm{fit}}(y)
    =v_0+S(J^*WJ)^{-1}J^*W(y-Lv_0).
 \label{eq:affine-normalized-fit}
\end{equation}
It satisfies $\mathcal Nv_{\mathrm{fit}}(y)=c$, depends affinely and smoothly on $y$, and has the same coefficient stability bound~\eqref{eq:fit-stability}.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:unique-smooth-linear-fit} to $y-Lv_0$. The constraint follows from $\mathcal NS=0$.
\end{proof}

For amplitude data one can impose $A(\mathbf1)=1$. For kernel data one can impose the vacuum condition $T_K\mathbf1=\mathbf1$ by setting $\mathcal N(K)=T_K\mathbf1$. Choosing the affine ansatz within either constraint fixes the amplitude scale throughout fitting.

For the linear projections $\Pi_{\mathrm{fit}}$ of~\eqref{eq:fit-projection} on a functor $V$, compatibility with comparison maps is expressed by
\[
 \Pi_{\mathrm{fit},D'}V(f)=V(f)\Pi_{\mathrm{fit},D},
       \qquad f:D\to D'.
\]
When these equations hold, the retained images form a subfunctor.

\section{Boundary measurements and computations}
\label{sec:implementation}

\subsection{Determining the transfer eigenvalues}

In the family~\eqref{eq:finite_group_two_parameter_weight}, measure
\[
 m=\langle e_1,S_1 e_1\rangle,\qquad
 b=\langle e_1,S_2 e_1\rangle .
\]
These are linear functions of the data $(S_1,S_2)$. Form the variance
$d=b-m^2$. Since $m=(\alpha+\beta)/2$ and $d=(\alpha-\beta)^2/4$,
\[
 \{\alpha,\beta\}=\{m+\sqrt d,m-\sqrt d\}.
\]
The two-mode compressions of all powers are symmetric in $\alpha,\beta$ and hence cannot
distinguish their order. At fixed $m$ the measurement $b$ separates the
models in Proposition~\ref{prop:finite_group_matched_positive_models}.
It also determines whether the third state in Section~\ref{subsec:observable}
is needed. On the feasible data the two ordered eigenvalues are locally
H\"older continuous of order $1/2$. For $|m|<1/2$, increasing
$b$ from $m^2$ by $\varepsilon$ changes each eigenvalue by
$\sqrt{\varepsilon}$, so this exponent is sharp at coalescence.

\subsection{Interface dimension and the comparison graph}

For $k$ independent channels with $a=1/4$, the retained space has dimension $2^k$. The operator norm of its two-step defect is $1/16$, while the Hilbert--Schmidt norm is $\sqrt{(1+1/256)^k-1}$. Thus a uniform operator norm bound gives no dimension-independent Hilbert--Schmidt bound in this example. Figure~\ref{fig:diagnostic_constants} compares this dependence with the cost of enforcing linear comparisons.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}
 \pgfplotstableread[col sep=comma,row sep=\\]{
channels,hs_residual,operator_residual\\
1,0.0625,1/16\\
2,0.0884746222883291,1/16\\
3,0.1084646761477315,1/16\\
4,0.12536662787913194,1/16\\
5,0.14030122986679577,1/16\\
6,0.15384270352133436,1/16\\
7,0.16633183369721033,1/16\\
8,0.1779904500332357,1/16\\
9,0.18897249177583358,1/16\\
10,0.1993899375333698,1/16\\
11,0.20932724481244752,1/16\\
12,0.2188499693277514,1/16\\
13,0.2280101974163239,1/16\\
14,0.23685012305334577,1/16\\
15,0.24540448962447176,1/16\\
16,0.25370230791545456,1/16\\
17,0.2617680963755361,1/16\\
18,0.2696227965833305,1/16\\
19,0.2772844621588986,1/16\\
20,0.284768786072103,1/16\\
21,0.29208951037960174,1/16\\
22,0.2992587489124524,1/16\\
23,0.30628724449397376,1/16\\
24,0.3131845762180539,1/16\\
25,0.3199593281446016,1/16\\
26,0.3266192278381174,1/16\\
27,0.33317126108398504,1/16\\
28,0.33962176760262064,1/16\\
29,0.3459765214700993,1/16\\
30,0.35224079912795764,1/16\\
31,0.3584194372441385,1/16\\
32,0.3645168822155763,1/16\\
33,0.37053723274130884,1/16\\
34,0.3764842766151034,1/16\\
35,0.382361522668094,1/16\\
36,0.38817222861999995,1/16\\
37,0.39391942546121256,1/16\\
38,0.39960593887922885,1/16\\
39,0.40523440815548517,1/16\\
40,0.41080730288794554,1/16\\
41,0.4163269378372994,1/16\\
42,0.4217954861475955,1/16\\
43,0.42721499115347267,1/16\\
44,0.4325873769541991,1/16\\
45,0.43791445790820455,1/16\\
46,0.4431979471796717,1/16\\
47,0.44843946445022115,1/16\\
48,0.45364054289314476,1/16\\
49,0.45880263549448524,1/16\\
50,0.46392712079411047,1/16\\
51,0.46901530811044895,1/16\\
52,0.47406844230446116,1/16\\
53,0.4790877081314915,1/16\\
54,0.48407423422369644,1/16\\
55,0.48902909674061595,1/16\\
56,0.49395332272102566,1/16\\
57,0.4988478931653706,1/16\\
58,0.5037137458747456,1/16\\
59,0.5085517780694836,1/16\\
60,0.5133628488078774,1/16\\
61,0.5181477812233412,1/16\\
62,0.5229073645963684,1/16\\
63,0.5276423562759349,1/16\\
64,0.5323534834634818,1/16\\
}\defectdata
\pgfplotstableread[col sep=comma,row sep=\\]{
vertices,path_correction_constant,complete_correction_constant\\
2,0.7071067811865476,0.7071067811865475\\
3,1.0000000000000002,0.5773502691896258\\
4,1.3065629648763766,0.5\\
5,1.618033988749895,0.4472135954999579\\
6,1.931851652578137,0.4082482904638631\\
7,2.246979603717467,0.3779644730092272\\
8,2.562915447741506,0.35355339059327373\\
9,2.879385241571818,0.3333333333333333\\
10,3.1962266107498296,0.31622776601683794\\
11,3.5133370916661346,0.30151134457776363\\
12,3.830648787770196,0.2886751345948129\\
13,4.148114905279376,0.2773500981126146\\
14,4.465702135190255,0.2672612419124244\\
15,4.783386116752819,0.2581988897471611\\
16,5.1011486186891615,0.25\\
17,5.418975723729711,0.24253562503633297\\
18,5.73685662283492,0.23570226039551587\\
19,6.054782792720498,0.22941573387056174\\
20,6.372747421591199,0.22360679774997896\\
21,6.690744999827371,0.2182178902359924\\
22,7.0087710228420335,0.21320071635561041\\
23,7.326821771793457,0.20851441405707477\\
24,7.644894149339243,0.20412414523193154\\
25,7.962985554954351,0.2\\
26,8.281093789118481,0.19611613513818404\\
27,8.599216978862197,0.19245008972987526\\
28,8.917353519312549,0.1889822365046136\\
29,9.235502027365877,0.18569533817705186\\
30,9.553661304648658,0.18257418583505536\\
31,9.871830307664103,0.1796053020267749\\
32,10.190008123548102,0.17677669529663687\\
33,10.508193950242552,0.17407765595569785\\
34,10.82638708017425,0.17149858514250882\\
35,11.144586886736413,0.1690308509457033\\
36,11.462792813026693,0.16666666666666666\\
37,11.781004362415866,0.1643989873053573\\
38,12.099221090606221,0.16222142113076254\\
39,12.417442598914814,0.16012815380508713\\
40,12.735668528564203,0.15811388300841897\\
41,13.053898555811847,0.15617376188860607\\
42,13.372132387773856,0.1543033499620919\\
43,13.690369758833636,0.15249857033260467\\
44,14.008610427540475,0.15075567228888181\\
45,14.326854173921763,0.14907119849998599\\
46,14.645100797146792,0.14744195615489714\\
47,14.963350113488426,0.14586499149789456\\
48,15.281601954539584,0.14433756729740646\\
49,15.599856165650154,0.14285714285714285\\
50,15.918112604548798,0.1414213562373095\\
51,16.236371140129535,0.14002800840280097\\
52,16.554631651376653,0.1386750490563073\\
53,16.872894026413018,0.13736056394868904\\
54,17.19115816165209,0.13608276348795434\\
55,17.50942396104612,0.13483997249264842\\
56,17.827691335410336,0.1336306209562122\\
57,18.14596020182005,0.13245323570650439\\
58,18.46423048307484,0.13130643285972254\\
59,18.782502107208717,0.13018891098082389\\
60,19.10077500705494,0.12909944487358055\\
61,19.419049119854847,0.12803687993289598\\
62,19.737324386897466,0.1270001270001905\\
63,20.055600753204153,0.1259881576697424\\
64,20.37387816723154,0.125\\
}\graphdata
\begin{groupplot}[
  group style={group size=2 by 1,horizontal sep=1.55cm},
  width=.38\textwidth,height=.265\textwidth,scale only axis,
  axis lines=left,axis line style={black!75,-},tick align=outside,
  tick style={black!75},xtick={1,16,32,48,64},xmin=1,xmax=65,
  ymajorgrids,grid style={black!14},scaled ticks=false,
  every axis/.append style={font=\normalsize},
  every axis plot/.append style={line width=1.15pt,no marks},
  title style={yshift=1pt},xlabel style={yshift=1pt}]
 \nextgroupplot[title={(a) Two-step defect},xlabel={Channels $k$},
  ymin=0,ymax=.565,ytick={0,.1,.2,.3,.4,.5},
  yticklabel style={/pgf/number format/fixed}]
 \addplot[teal!85!black] table[x=channels,y=hs_residual]{\defectdata};
 \addplot[orange!72!black,dashed] table[x=channels,y expr={\thisrow{operator_residual}}]{\defectdata};
 \node[anchor=west] at (axis cs:20,.247) {Hilbert--Schmidt};
 \node[anchor=west] at (axis cs:20,.117) {Operator};
 \nextgroupplot[title={(b) Correction constant},xlabel={Vertices $N$},
  xmin=2,xtick={2,16,32,48,64},ymode=log,ymin=.09,ymax=29,
  ytick={.1,1,10},yticklabels={$0.1$,$1$,$10$},minor y tick num=0]
 \addplot[teal!85!black] table[x=vertices,y=path_correction_constant]{\graphdata};
 \addplot[orange!72!black,dashed] table[x=vertices,y=complete_correction_constant]{\graphdata};
 \node[anchor=west] at (axis cs:30,4.1) {Path};
 \node[anchor=west] at (axis cs:16,.54) {Complete graph};
 \end{groupplot}
\end{tikzpicture}
\caption{The two norms of $\Delta^{(k)}$ for $a=1/4$ (left) and the correction constant $1/\sqrt{\lambda_2(L_G)}$ for unweighted comparisons (right). The right ordinate is logarithmic. Lines join the values at integer arguments.}
\label{fig:diagnostic_constants}
\end{figure}

Under the unitary identifications of Proposition~\ref{prop:comparison_graph_gap}, the correction constant is asymptotic to $N/\pi$ on the path and equals $N^{-1/2}$ on the complete graph. These constants use the square root of the sum of squared edge errors. Keeping the same vertex norm and measuring the root mean square error per edge multiplies the constants by $\sqrt{|E(G)|}$. They then grow as $N^{3/2}/\pi$ and $\sqrt{(N-1)/2}$, respectively.

\subsection{Finite-group sums and matrix calculations}
\label{subsec:reproducibility}

The program \texttt{anc/reproduce.py} evaluates the finite sums for
$\mathbb Z_2$, $\mathbb Z_3$, $\mathbb Z_2\times\mathbb Z_2$ and $S_3$.
Its 400 BF identities include a triangulated disk with an interior vertex and
a sphere obtained by gluing two disks. It also applies the BF annulus to every
conjugacy-class indicator, giving 47 scalar equalities. The cyclic group of order
three distinguishes the identity from the inversion that would result from
reversing the incoming holonomy twice. On $S_3$ the two boundary
orders $cba$ and $abc$ give distinct flatness indicators for 36 of
the 216 triples. The disk calculation uses $cba$ for edges traversed
in the order $a,b,c$.

For $(\alpha,\beta)=(1/4,-1/4)$ and $(3/8,1/8)$ the program forms the transfer
matrices from the plaquette weights. In each case it evaluates the 36 pairs
$1\le m,n\le6$ and all $1{,}023$ compositions of lengths one through ten.
For six steps there are 32 sets of cuts. For each of the $\binom{32}{2}=496$
pairs the program checks the signed identity in Theorem~\ref{thm:two-cuts}
and~\eqref{eq:cross-pairs} for a fixed positive
contraction with $[S_1,S_2]\ne0$ and for a sequence of different contractions.
The signed identities and Hilbert--Schmidt bounds use rational arithmetic. The trace and operator
norms use numerical singular values.

For example, three blocks of lengths $1,2,3$ give the coefficient $11$ in
Corollary~\ref{cor:sharp_schedule_bound}. Weighting the separated pairs gives
$2+3\rho+3\rho^2+2\rho^3+\rho^4$. For $\rho=1/2$ the limiting ratio in
Proposition~\ref{prop:gauge-sharp} is therefore $73/16$. At
$\varepsilon=10^{-2},10^{-3},10^{-4}$ the ratios computed from the four
holonomies are $4.56037527$, $4.56247875$ and $4.56249979$, respectively.

At the same three values of $\varepsilon$ the program evaluates the example
of Corollary~\ref{cor:sharp_schedule_bound} for five compositions.
It checks tensor products through seven channels, including the ranks of
$H_1$ and the multiplicities of the defect eigenvalues. It computes the graph
Laplacian spectra numerically for $2\le N\le64$.

For Proposition~\ref{prop:binary-partition} the program uses
$N=16,64,256$, $n=6$, $K=\varnothing$ and $L=\{1,3\}$. At $\rho=1/2$
the ratios are $1.89921$, $3.70597$ and $4.33476$, with limit $73/16$.
For Proposition~\ref{cor:optimal-memory} it compares the first $2r-1$
powers and the spectrum of the error at $2r$ for $r=2,3$, including
examples with singular $H_{r-1}$.

\subsection{Truncations of four-dimensional amplitudes}

For the Engle--Pereira--Rovelli--Livine (EPRL) and Freidel--Krasnov (FK) models \cite{EnglePereiraRovelliLivine2008EPRL,FreidelKrasnov2008FK,Perez2013SpinFoamReview}, consider a fixed spin cutoff and a finite basis on the common exterior boundary. Assume that the internal sums and integrals defining each amplitude are finite and that the contractions use the same gauge fixing. One can then compare two subdivision orders. Hypercuboidal and curvature-restricted amplitudes provide examples of such discretizations \cite{BahrSteinhaus2017HypercuboidalRenorm,BahrRabuffoSteinhaus2018RenormCurvature}. With fixed face and edge normalizations, one can compare a directly contracted block with two products of truncated subblocks, one for each order. Theorem~\ref{thm:assembly_error} bounds each difference once the local errors and intermediate norms are known. For a sequence of contractive transfers, Theorem~\ref{thm:two-cuts} gives a bound in terms of transitions into and out of the discarded spaces.

At cutoff $j$, let $n_j$ be the largest strip length under consideration. Suppose each transfer $T_j$ is a self-adjoint contraction and write $\delta_{p,j}$ for its two-step defect norm. Assume all such comparisons at cutoff $j$ use the same isometry $s_j$. The condition $n_j^2\delta_{p,j}\to0$ gives uniform agreement through length $n_j$ for all subdivisions of the same strip. A common bound $\|D_j\|_{\mathrm{op}}\le\rho<1$ weakens this sufficient condition to $n_j\delta_{p,j}\to0$. Application to a continuum limit would also require compatible embeddings and estimates for the contribution of spins above the cutoff.

\section{Conclusion}
\label{sec:conclusion}

The two-step defect is the Gram matrix of the components that leave
the retained space in one step. Their first returns give a bound for
changing the positions of the intermediate projections. For nested
cuts the bound is optimal. On the Klein four-group one can approach
the optimal constants by varying the retained subspace. If the projection
averages over cells, positive semidefinite central Markov convolutions
on a fixed group satisfy the stricter estimate~\eqref{eq:gap} for
$0<\rho<1$ and $n\ge3$. Binary partitions recover the optimal nested
coefficients as the group order increases.

The rank of the block matrix of gluing defects counts the extra states
needed for exact amplitudes through a prescribed length. In the
independent-channel example this rank grows exponentially while the
operator norm of the two-step defect stays fixed. At each even step
the spectrum of~\eqref{eq:gamma} determines the least possible error
when all earlier powers are fixed. For a finite diagram with bilinear
gluing, closing the prescribed measurements under comparisons and partial
contractions determines the minimum quotient dimensions.

\section*{Acknowledgements}
The author thanks Xuexing Lu, Chenyu Zhai, and Jilin Wang for helpful discussions.

\medskip
\noindent\textbf{Funding.} Northeastern University Research Start-up Fund, No.\ 10011345052601.

\medskip
\noindent\textbf{Competing interests.} The author declares no competing interests.

\medskip
\noindent\textbf{Data and code.} With Python 3.10 or later and NumPy, \texttt{python3 anc/reproduce.py} generates all seven tables in \texttt{anc/results/} and compares the two used in Figure~\ref{fig:diagnostic_constants} with the supplied data.

\medskip
\noindent\textbf{Use of AI.} ChatGPT was used for proofreading and language polishing. It also assisted with mathematical derivations and the preparation of the numerical checks.

\renewcommand*{\bibfont}{\small}
\setlength{\bibitemsep}{5pt plus .5pt minus .5pt}
\printbibliography

\par\addvspace{1.6\baselineskip}
\noindent\begin{minipage}{\textwidth}
\raggedright
\textsc{Zhenyu Sun}\\[5pt]
School of Mathematics and Statistics\\
Northeastern University at Qinhuangdao\\
Qinhuangdao 066004, China\\[7pt]
\textit{Email}\enspace\href{mailto:sunzhenyu@neuq.edu.cn}{sunzhenyu@neuq.edu.cn}
\end{minipage}

\end{document}